%% file: main.tex
\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}

\usepackage[
  a4paper,
  top=27mm,
  bottom=29mm,
  left=25mm,
  right=25mm,
  headheight=16pt,
  headsep=7.5mm,
  footskip=11mm,
]{geometry}

\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array,tabularx}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[
  font=footnotesize,
  labelfont=bf,
  labelsep=period,
  skip=7pt,
]{caption}
\usepackage[
  unicode=true,
  bookmarks=true,
  bookmarksopen=true,
  bookmarksnumbered=true,
  colorlinks=true,
]{hyperref}

\definecolor{linknavy}{HTML}{142E54}
\definecolor{subgray}{HTML}{3C424A}
\definecolor{becink}{HTML}{0D6E5B}
\definecolor{becfill}{HTML}{E7F6F1}
\definecolor{beccore}{HTML}{14947A}
\definecolor{optink}{HTML}{1E568A}
\definecolor{optfill}{HTML}{EBF3FA}
\definecolor{extink}{HTML}{9E4B23}
\definecolor{extfill}{HTML}{FDF2EA}
\definecolor{outfill}{HTML}{EFECE6}
\definecolor{warnink}{HTML}{A63A3A}
\definecolor{warnfill}{HTML}{FBECEC}

\newcommand{\papertitle}{Bose--Einstein Condensation, Superfluid Stiffness, and Optical\\[0.14em]
  Drude Weight in the Three-Dimensional Bose--Hubbard Model}
\newcommand{\pdfpapertitle}{Bose-Einstein Condensation, Superfluid Stiffness, and Optical Drude Weight in the Three-Dimensional Bose-Hubbard Model}
\newcommand{\paperauthor}{Kou Misaki}
\newcommand{\affiliation}{Sakana AI, Japan}
\newcommand{\draftdate}{December 23, 2026}

\hypersetup{
  linkcolor  = linknavy,
  citecolor  = linknavy,
  urlcolor   = linknavy,
  pdftitle   = {\pdfpapertitle},
  pdfsubject = {Uniform Bose-Einstein condensation, off-diagonal long-range order, superfluid stiffness, and optical Drude weight in the three-dimensional canonical soft-core Bose-Hubbard model},
  pdfauthor  = {\paperauthor},
}

\fancypagestyle{paperfirst}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\thepage}%
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.25\linespacing\@plus0.35\linespacing}{0.55\linespacing}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.90\linespacing\@plus0.25\linespacing}{0.38\linespacing}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{0.55\linespacing\@plus0.15\linespacing}{-0.65em}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@secnumfont}{\bfseries}
\def\@seccntformat#1{\csname the#1\endcsname.\hspace{0.55em}}
\renewcommand{\tocsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\makebox[2.1em][l]{#2.}}}#3}

\def\l@section{\@tocline{1}{0.2pt}{0pt}{0pt}{\footnotesize\linespread{1.02}\selectfont}}
\def\@starttoc#1#2{\begingroup
  \setTrue{#1}%
  \par\addvspace{0.25\baselineskip}%
  \noindent{\normalfont\normalsize\bfseries #2}\par\nopagebreak\vspace{0.18\baselineskip}%
  \makeatletter
  \@input{\jobname.#1}%
  \if@filesw
    \@xp\newwrite\csname tf@#1\endcsname
    \immediate\@xp\openout\csname tf@#1\endcsname \jobname.#1\relax
  \fi
  \global\@nobreakfalse \endgroup
  \addvspace{0.35\baselineskip}%
  \let\tableofcontents\relax
}
\makeatother
\AddToHook{cmd/section/before}{\par\Needspace{8\baselineskip}}

\numberwithin{equation}{section}
\newtheoremstyle{bhthm}
  {8pt plus 2pt minus 1.5pt}
  {8pt plus 2pt minus 1.5pt}
  {\itshape}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\newtheoremstyle{bhrem}
  {6pt plus 2pt minus 1.5pt}
  {6pt plus 2pt minus 1.5pt}
  {\normalfont}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\theoremstyle{bhthm}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{bhrem}
\newtheorem{remark}[theorem]{Remark}

\AddToHook{env/theorem/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/lemma/before}{\par\Needspace{6\baselineskip}}

\renewenvironment{abstract}{%
  \par\vspace{0.42\baselineskip}%
  \begin{list}{}{%
    \setlength{\leftmargin}{8.5mm}%
    \setlength{\rightmargin}{8.5mm}%
    \setlength{\topsep}{0pt}%
    \setlength{\partopsep}{0pt}%
    \setlength{\parsep}{0pt}%
    \setlength{\itemsep}{0pt}%
    \setlength{\listparindent}{1.2em}%
  }%
  \item\relax
  \small\linespread{1.03}\selectfont
  \noindent{\bfseries Abstract.}\hspace{0.45em}\ignorespaces
}{%
  \end{list}%
  \par\vspace{0.32\baselineskip}%
}

\newcommand{\R}{\mathbb R}
\newcommand{\Nat}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\Id}{\mathbf 1}
\newcommand{\ind}{\mathbf 1}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\ip}[2]{\langle #1, #2\rangle}
\newcommand{\Tdim}{\mathcal T}
\newcommand{\Kdia}{K^{\mathrm{dia}}}
\newcommand{\Kkin}{K_{\mathrm{kin}}}
\newcommand{\cM}{\mathcal M}
\newcommand{\cC}{\mathcal C}
\newcommand{\cR}{\mathcal R}
\newcommand{\cF}{\mathcal F}
\newcommand{\gamm}{\gamma^{(1)}}
\newcommand{\Fphys}{F_{\mathrm{phys}}}
\newcommand{\Hphys}{H_{\mathrm{phys}}}
\newcommand{\Tphys}{T_{\mathrm{phys}}}
\newcommand{\Ups}{\Upsilon}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\begin{document}
\thispagestyle{paperfirst}
\input{opening}
\input{model}
\input{foundations}
\input{smallbox}
\input{reserves}
\input{multiscale}
\input{discussion}
\appendix
\input{verification}

\input{references}
\end{document}

%% file: opening.tex
\pdfbookmark[1]{Title and abstract}{title}
\begin{center}
  {\bfseries\fontsize{14.2pt}{18.4pt}\selectfont\papertitle\par}
  \vspace{0.55\baselineskip}
  {\normalsize\scshape\paperauthor\par}
  \vspace{0.12\baselineskip}
  {\small\itshape\affiliation\par}
  \vspace{0.14\baselineskip}
  {\footnotesize\color{subgray}\draftdate\par}
\end{center}

\begin{abstract}
Rigorous lattice proofs of Bose--Einstein condensation (BEC) have long relied on hard-core particle--hole symmetry at half filling via reflection positivity, or been restricted to grand-canonical or dilute low-filling regimes. Establishing explicit uniform lower bounds on condensation, off-diagonal long-range order (ODLRO), superfluid stiffness, and optical Drude weight simultaneously in a single canonical soft-core sector up to and beyond commensurate unit filling has remained a central challenge. Here we prove uniform finite-volume and bulk lower bounds for all four quantities in the standard three-dimensional Bose--Hubbard model \(\Hphys = -t \sum_{\langle x,y\rangle} (b_x^\dagger b_y + b_y^\dagger b_x) + \frac{U}{2} \sum_{x \in \Lambda_\ell} n_x(n_x - 1)\) (\(t > 0\)) on every periodic simple cubic lattice \(\Lambda_\ell = (\Z/\ell\Z)^3\) (\(\ell \ge 3\)) in the canonical \(N\)-particle symmetric sector, with no local occupation cutoff, no parity restriction on \(\ell\), and no particle--hole symmetry. Throughout the uniform parameter wedge
\[
  \ell \ge 3, \qquad
  0 < \rho = N/\ell^3 \le 2, \qquad
  0 < g = U/t \le 2^{-26}, \qquad
  0 \le \Tdim = k_B \Tphys/t \le 2^{-18} g\rho,
\]
covering both the ground state (\(\Tdim = 0\)) and strictly positive temperatures, the zero-momentum condensate fraction \(q_0\), every entry of the one-body density matrix \(\gamm_{xy} = \langle b_x^\dagger b_y\rangle\), the superfluid stiffness \(\Ups_{j,\ell}\), and the two-sided optical Drude weight \(D_{j,\ell}\) satisfy
\[
  q_0 \ge \frac{83}{100}, \qquad
  \gamm_{xy} \ge \frac{33\rho}{50}, \qquad
  2\rho \ge D_{j,\ell} \ge \frac{\Ups_{j,\ell}}{t} \ge \frac{161\rho}{100}
\]
for all sites \(x,y \in \Lambda_\ell\) and axes \(j \in \{0,1,2\}\), retaining over \(80\%\) of the zero-temperature ideal Bose gas condensate fraction, stiffness, and Drude weight (\(q_0 = 1\), \(D = \Ups/t = 2\rho\)) and \(66\%\) of uniform one-body coherence (\(\gamm_{xy} = \rho\)). We derive the optical measure \(\cM_{j,\ell}\) from linearized von Neumann dynamics and use the exact finite-temperature equal-energy current identity separating \(D_{j,\ell}\) from \(\Ups_{j,\ell}/t\) (which vanishes upon cooling to \(\Tdim = 0\)) to transfer the stiffness bound to \(D_{j,\ell}\). The bounds persist along all integer side lengths \(\ell \to \infty\) both at arbitrary fixed density \(\rho_* \in (0,2]\) (\(N_\ell = \lceil \rho_*\ell^3\rceil\)) and at exact commensurate unit filling \(N_\ell = \ell^3\) with fixed \(\Tdim = g^2/2 > 0\), where the finite-volume optical measures admit vaguely convergent subsequences and every vague limit \(\nu\) retains a zero-frequency Drude atom \(\nu(\{0\}) \ge 8/5\). The proof splits at the healing scale \(\ell = 800 h\) (\(h = (g\rho)^{-1/2}\)), combining Neumann-cube kinetic and canonical entropy bounds for small boxes with uniform local density caps, discrete-mesh path traces, multiscale marked-particle role exchanges with periodic Lipschitz detours, and divergence-free configuration-space circulations for large boxes. All seventeen public theorems are formally verified from first principles in Lean~4.36.0.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

The three-dimensional soft-core Bose--Hubbard model~\cite{fwgf1989,freericks1996} is the foundational lattice Hamiltonian for interacting bosons in optical lattices~\cite{jaksch1998,greiner2002}. Working in the canonical \(N\)-particle symmetric sector on the periodic simple cubic torus \(\Lambda_\ell = (\Z/\ell\Z)^3\) of arbitrary integer side length \(\ell \ge 3\) and volume \(V = \ell^3\), with nearest-neighbor hopping \(t > 0\), on-site repulsion \(U \ge 0\), and unrestricted local occupation \(n_x \in \{0, 1, \dots, N\}\), the microscopic Hamiltonian is
\begin{equation}\label{eq:intro-H}
  \Hphys = -t \sum_{\langle x,y\rangle} (b_x^\dagger b_y + b_y^\dagger b_x)
    + \frac{U}{2} \sum_{x \in \Lambda_\ell} n_x(n_x - 1),
\end{equation}
where each undirected nearest-neighbor bond \(\langle x,y\rangle\) is counted once and the constant chemical-potential term \(-\mu N\) is omitted at fixed \(N\). At commensurate unit filling \(\rho = N/V = 1\), worm-algorithm quantum Monte Carlo places the zero-temperature superfluid--Mott transition at \(U_c/t = 29.34(2)\) and maps the finite-temperature phase boundary~\cite{cps2007}, while weak-coupling Bogoliubov theory expands about a macroscopically occupied zero mode~\cite{voss2001}. Here we ask how much condensation and superfluid response can be established rigorously directly from~\eqref{eq:intro-H} at prescribed particle number.

From the standpoint of condensed-matter physics, a three-dimensional Bose superfluid is characterized jointly by four macroscopic equilibrium and linear-response signatures: (i)~a macroscopic zero-momentum condensate fraction \(q_0 = \langle u_0, \gamm u_0\rangle / N > 0\) in the Penrose--Onsager sense~\cite{po1956}; (ii)~uniform off-diagonal long-range order (ODLRO)~\cite{yang1962} in the one-body density matrix \(\gamm_{xy} = \langle b_x^\dagger b_y\rangle\) at every separation; (iii)~a strictly positive superfluid stiffness (helicity modulus) \(\Ups_{j,\ell} = (\ell^2/V)\Fphys''(0) > 0\) measuring the equilibrium free-energy curvature under a Peierls phase twist~\cite{fbj1973}; and (iv)~a persistent zero-frequency Drude weight \(D_{j,\ell} > 0\) in the spatially uniform Kubo optical response \(\re\sigma(\omega + \ii 0^+) = \pi\dd\cM(\omega)\)~\cite{kubo1957}, which matches the ground-state flux curvature at zero temperature~\cite{kohn1964,ss1990} but can differ from the static stiffness at positive temperature~\cite{swz1993,ms2008,mg2016}.

Classical rigorous benchmarks illustrate why controlling all four signatures together in a canonical soft-core lattice gas is challenging. Reflection positivity and infrared bounds prove BEC for three-dimensional hard-core lattice bosons at average half filling on even bipartite lattices~\cite{dls1978,kls1988,alssy2004}, whereas allowing unrestricted soft-core occupation, moving to unit filling, or allowing odd side lengths breaks that symmetry. In the continuum, Gross--Pitaevskii results prove condensation and superfluidity in a trapped dilute scaling limit~\cite{ls2002,lssy2005,lsy2002}. For soft-core bosons on the simple cubic lattice, grand-canonical infrared-bound studies have addressed weak coupling~\cite{sank2013,sank2018}, and a recent preprint proves canonical BEC at sufficiently low filling for every fixed positive repulsion~\cite{goelbh}. Whether explicit, volume-uniform bounds on condensation, ODLRO, superfluid stiffness, and optical Drude weight can be obtained simultaneously in a prescribed canonical sector up to \(N = 2V\) (including exact commensurate unit filling \(N = V\), where double and higher site occupancies remain unconstrained) across all integer box sizes \(\ell \ge 3\) and fixed positive temperatures requires a method independent of reflection positivity and ensemble equivalence.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\node[anchor=north west,font=\footnotesize\bfseries,text=linknavy,inner sep=0pt]
  at (0.10,11.18) {(a) Certified superfluid and BEC region in the \((g = U/t,\,\Tdim = k_B\Tphys/t)\) plane (\(0 < \rho \le 2\), all \(\ell \ge 3\))};

\begin{scope}
  \clip (1.58,6.40) rectangle (15.10,10.75);
  \fill[white] (1.58,6.40) rectangle (15.10,10.75);

  \fill[outfill!85] (1.58,6.40) rectangle (15.10,10.75);
  \begin{scope}
    \clip (1.58,6.40) rectangle (15.10,10.75);
    \foreach \xh in {-3.2,-2.75,...,15.6} {
      \draw[subgray!16,line width=0.38pt] (\xh,6.35) -- ++(4.7,4.7);
    }
  \end{scope}

  \fill[becfill] (1.58,6.40) -- (9.78,6.40) -- (9.78,10.15) -- cycle;

  \fill[beccore,fill opacity=0.07] (1.58,6.40) -- (9.78,6.40) -- (9.78,7.05) -- cycle;

  \draw[becink,line width=1.45pt] (1.58,6.40) -- (9.78,10.15);
  \draw[becink,line width=1.45pt] (9.78,6.40) -- (9.78,10.15);
  \draw[becink,line width=2.2pt] (1.58,6.40) -- (9.78,6.40);

  \draw[optink,line width=1.5pt]
    (1.58,6.40) .. controls (4.70,6.41) and (7.60,6.47) .. (9.78,6.64);
  \fill[optink] (9.78,6.64) circle (2.3pt);

  \fill[white] (10.42,6.40) rectangle (10.72,10.75);
  \draw[subgray!65,densely dashed,line width=0.65pt] (10.42,6.40) -- (10.42,10.75);
  \draw[subgray!65,densely dashed,line width=0.65pt] (10.72,6.40) -- (10.72,10.75);

  \fill[extfill,fill opacity=0.78] (13.35,6.40) .. controls (13.60,7.35) and (14.25,7.80) .. (15.10,7.90) -- (15.10,6.40) -- cycle;
  \draw[extink!70,densely dotted,line width=0.85pt] (13.35,6.40) .. controls (13.60,7.35) and (14.25,7.80) .. (15.10,7.90);

  \path (1.58,6.40) -- node[pos=0.38,sloped,above=3.2pt,font=\fontsize{6.0pt}{6.8pt}\selectfont\bfseries,text=becink,
        fill=white,fill opacity=0.90,text opacity=1,inner sep=1.4pt,rounded corners=1pt]
        {Upper endpoint \(\Tdim = 2^{-18} g\rho\) (included)} (9.78,10.15);

  \node[anchor=east,font=\fontsize{5.9pt}{7.2pt}\selectfont,text=becink,align=right]
    at (9.66,7.72)
    {\textbf{Certified BEC / superfluid}\\
     all \(\ell \ge 3,\; 0 < \rho \le 2\)\\
     \(q_0 \ge \tfrac{83}{100},\;\; \gamm_{xy} \ge \tfrac{33\rho}{50}\)\\
     \(2\rho \ge D \ge \Ups/t \ge \tfrac{161\rho}{100}\)};

  \node[anchor=east,font=\fontsize{5.8pt}{6.7pt}\selectfont,text=optink,align=right]
    at (9.66,6.84)
    {\textbf{Unit filling \(\rho=1,\;\Tdim = g^2/2 > 0\)} (\(\nu(\{0\}) \ge 8/5\))};
  \draw[optink,->,line width=0.6pt] (7.55,6.72) -- (7.75,6.50);

  \node[anchor=north west,font=\fontsize{5.95pt}{7.1pt}\selectfont,text=subgray,align=left,
        fill=white,fill opacity=0.92,text opacity=1,inner sep=2.2pt,rounded corners=1.4pt]
    at (1.76,10.58)
    {\textbf{Unproved exterior}: critical temperature \(T_c(g,\rho)\)\\[-0.4pt]
     and normal-fluid crossover not located here};

  \node[anchor=north west,font=\fontsize{5.95pt}{7.1pt}\selectfont,text=subgray,align=left,
        fill=white,fill opacity=0.92,text opacity=1,inner sep=2.2pt,rounded corners=1.4pt]
    at (10.94,10.42)
    {\textbf{Unproved larger-\(g\) regime}\\
     Bounds do not locate \(T_c\) or\\[-0.4pt]
     Mott phase boundary};

  \node[font=\fontsize{5.9pt}{7.0pt}\selectfont,text=extink,align=center]
    at (14.26,7.00)
    {Mott regime\\[-0.4pt]\textit{(\(\rho=1\), strong \(g\),}\\[-0.4pt]\textit{outside scope)}};
\end{scope}

\draw[subgray!75,line width=0.65pt] (1.58,6.40) rectangle (15.10,10.75);

\foreach \yb in {6.40, 10.75} {
  \fill[white] (10.42,{\yb-0.08}) rectangle (10.72,{\yb+0.08});
  \draw[subgray!80,line width=0.7pt] (10.37,{\yb-0.11}) -- (10.49,{\yb+0.11});
  \draw[subgray!80,line width=0.7pt] (10.65,{\yb-0.11}) -- (10.77,{\yb+0.11});
}

\fill[white] (1.58,6.40) circle (4.3pt);
\fill[linknavy] (1.58,6.40) circle (2.9pt);

\draw[subgray!80,line width=0.65pt] (1.58,6.40) -- (1.58,6.28);
\node[below=1.5pt,font=\scriptsize,text=linknavy] at (1.58,6.28) {\(0\)};
\draw[becink,line width=0.75pt] (9.78,6.40) -- (9.78,6.28);
\node[below=1.5pt,font=\scriptsize,text=becink] at (9.78,6.28) {\(2^{-26}\)};
\draw[extink!80,line width=0.65pt] (13.35,6.40) -- (13.35,6.28);
\node[below=1.5pt,font=\fontsize{6.1pt}{7pt}\selectfont,text=extink] at (13.35,6.28) {\(U_c/t \approx 29.3\) (\(\rho=1\))};

\node[anchor=west,font=\fontsize{6.0pt}{6.9pt}\selectfont,text=linknavy]
  at (1.94,6.04) {Ideal (\(g=\Tdim=0\)): \(q_0=1,\;\gamm_{xy}=\rho,\;D=\Ups/t=2\rho\)};
\node[font=\footnotesize] at (8.34,5.60) {Dimensionless repulsion \(g = U/t\) (axis broken past \(2^{-26}\))};

\draw[subgray!80,line width=0.65pt] (1.58,6.40) -- (1.46,6.40);
\node[left=1.5pt,font=\scriptsize] at (1.46,6.40) {\(0\)};
\draw[becink,line width=0.75pt] (1.58,10.15) -- (1.46,10.15);
\node[left=1.5pt,font=\fontsize{6.0pt}{6.9pt}\selectfont,text=becink] at (1.46,10.15) {\(2^{-44}\rho\)};
\node[rotate=90,font=\footnotesize] at (0.24,8.58) {Temperature \(\Tdim = k_B\Tphys/t\)};

\node[anchor=north west,font=\footnotesize\bfseries,text=linknavy,inner sep=0pt]
  at (0.10,5.20) {(b) Certified bounds vs.\ ideal ceiling};

\begin{scope}
  \clip (0.10,1.18) rectangle (7.95,4.82);
  \fill[white] (0.10,1.18) rectangle (7.95,4.82);

  \draw[linknavy!70,densely dashed,line width=0.75pt] (7.20,1.56) -- (7.20,4.36);
  \draw[subgray!45,densely dotted,line width=0.60pt] (6.24,1.56) -- (6.24,4.36);
  \draw[subgray!65,line width=0.55pt] (2.40,1.56) -- (7.48,1.56);
  \draw[subgray!65,line width=0.55pt] (2.40,1.56) -- (2.40,4.36);

  \foreach \fv/\fl in {0/0, 0.5/0.5, 0.8/0.8, 1.0/1.0} {
    \pgfmathsetmacro{\tx}{2.40+4.80*\fv}
    \draw[subgray!65,line width=0.55pt] (\tx,1.56) -- (\tx,1.47);
    \node[below=0.5pt,font=\fontsize{6.0pt}{7pt}\selectfont,text=subgray] at (\tx,1.47) {\(\fl\)};
  }
  \node[font=\fontsize{5.9pt}{6.8pt}\selectfont\bfseries,text=linknavy,anchor=south] at (7.20,4.38) {ideal};

  \node[anchor=east,font=\fontsize{6.3pt}{7.2pt}\selectfont,text=subgray] at (2.32,3.98) {Condensate \(q_0\)};
  \fill[outfill] (2.40,3.81) rectangle (6.384,4.15);
  \fill[becfill] (6.384,3.81) rectangle (7.20,4.15);
  \draw[becink,line width=0.8pt] (6.384,3.81) rectangle (7.20,4.15);
  \draw[becink,line width=1.4pt] (6.384,3.77) -- (6.384,4.19);
  \node[anchor=east,font=\fontsize{5.8pt}{6.7pt}\selectfont\bfseries,text=becink] at (6.30,3.98) {\(\ge 83/100\) (\(4/5\))};
  \node[anchor=west,font=\fontsize{5.8pt}{6.7pt}\selectfont,text=linknavy] at (7.26,3.98) {\(1\)};

  \node[anchor=east,font=\fontsize{6.3pt}{7.2pt}\selectfont,text=subgray] at (2.32,3.28) {ODLRO \(\gamm_{xy}/\rho\)};
  \fill[outfill] (2.40,3.11) rectangle (5.568,3.45);
  \fill[becfill] (5.568,3.11) rectangle (7.20,3.45);
  \draw[becink,line width=0.8pt] (5.568,3.11) rectangle (7.20,3.45);
  \draw[becink,line width=1.4pt] (5.568,3.07) -- (5.568,3.49);
  \node[anchor=east,font=\fontsize{5.8pt}{6.7pt}\selectfont\bfseries,text=becink] at (5.48,3.28) {\(\ge 33/50\) (\(3/5\))};
  \node[anchor=west,font=\fontsize{5.8pt}{6.7pt}\selectfont,text=linknavy] at (7.26,3.28) {\(1\)};

  \node[anchor=east,font=\fontsize{6.3pt}{7.2pt}\selectfont,text=subgray] at (2.32,2.58) {Stiffness \(\Ups/(2t\rho)\)};
  \fill[outfill] (2.40,2.41) rectangle (6.264,2.75);
  \fill[becfill] (6.264,2.41) rectangle (7.20,2.75);
  \draw[becink,line width=0.8pt] (6.264,2.41) rectangle (7.20,2.75);
  \draw[becink,line width=1.4pt] (6.264,2.37) -- (6.264,2.79);
  \node[anchor=east,font=\fontsize{5.8pt}{6.7pt}\selectfont\bfseries,text=becink] at (6.18,2.58) {\(\ge 161/200\) (\(4/5\))};
  \node[anchor=west,font=\fontsize{5.8pt}{6.7pt}\selectfont,text=linknavy] at (7.26,2.58) {\(1\)};

  \node[anchor=east,font=\fontsize{6.3pt}{7.2pt}\selectfont,text=subgray] at (2.32,1.90) {Drude \(D/(2\rho)\)};
  \fill[outfill] (2.40,1.73) rectangle (6.264,2.07);
  \fill[optfill] (6.264,1.73) rectangle (7.20,2.07);
  \draw[optink,line width=0.8pt] (6.264,1.73) rectangle (7.20,2.07);
  \draw[optink,line width=1.4pt] (6.264,1.69) -- (6.264,2.11);
  \node[anchor=east,font=\fontsize{5.8pt}{6.7pt}\selectfont\bfseries,text=optink] at (6.18,1.90) {\(D \ge \Ups/t\) (\(=\) at \(\Tdim{=}0\))};
  \node[anchor=west,font=\fontsize{5.8pt}{6.7pt}\selectfont,text=linknavy] at (7.26,1.90) {\(1\)};
\end{scope}
\draw[subgray!75,line width=0.65pt] (0.10,1.18) rectangle (7.95,4.82);

\node[anchor=north west,font=\footnotesize\bfseries,text=linknavy,inner sep=0pt]
  at (8.35,5.20) {(c) Optical spectral measure (\(\re\sigma = \pi\dd\cM\))};

\begin{scope}
  \clip (8.35,1.18) rectangle (15.10,4.82);
  \fill[white] (8.35,1.18) rectangle (15.10,4.82);

  \draw[subgray!75,line width=0.65pt,->] (8.70,2.28) -- (14.78,2.28);
  \node[font=\fontsize{6.1pt}{7pt}\selectfont,text=subgray,anchor=north] at (14.56,2.22) {\(\omega\)};
  \node[font=\fontsize{6.1pt}{7pt}\selectfont,text=optink,anchor=north] at (11.65,2.22) {\(0\)};

  \draw[optink,line width=2.1pt,->] (11.65,2.28) -- (11.65,4.48);
  \node[anchor=west,font=\fontsize{5.9pt}{7.1pt}\selectfont\bfseries,text=optink,align=left,
        fill=white,fill opacity=0.92,text opacity=1,inner sep=1.2pt]
    at (11.82,4.18)
    {Drude atom \(\cM(\{0\}) = D\)\\[-0.3pt]
     \(\ge 8\rho/5\) (\(\ge 161\rho/100\))};

  \foreach \dx/\hh in {0.58/0.46, 0.90/0.62, 1.26/0.38, 1.60/0.29, 1.98/0.20, 2.32/0.14} {
    \draw[extink!85,line width=0.95pt] ({11.65+\dx},2.28) -- ({11.65+\dx},{2.28+\hh});
    \draw[extink!85,line width=0.95pt] ({11.65-\dx},2.28) -- ({11.65-\dx},{2.28+\hh});
  }

  \node[anchor=east,font=\fontsize{5.8pt}{6.9pt}\selectfont,text=extink,align=right]
    at (11.30,3.44)
    {Regular lines \(\omega \ne 0\)\\[-0.3pt]
     total mass \(\le 39\rho/100\)};
  \draw[extink!85,->,line width=0.55pt] (10.62,3.16) -- (10.74,2.92);

  \fill[optfill!75] (8.52,1.28) rectangle (14.93,1.88);
  \node[font=\fontsize{5.8pt}{7.1pt}\selectfont,text=linknavy,align=center] at (11.725,1.58)
    {\(f\)-sum rule: \(\cM(\R) = \langle\Kdia_j\rangle/V \le 2\rho\)\\[-0.2pt]
     At \(\rho=1,\;\Tdim=g^2/2\): every vague limit has \(\nu(\{0\}) \ge 8/5\)};
\end{scope}
\draw[subgray!75,line width=0.65pt] (8.35,1.18) rectangle (15.10,4.82);

\draw[subgray!55,line width=0.55pt] (0.10,0.92) -- (15.10,0.92);
\draw[subgray!55,line width=0.55pt] (0.10,0.12) -- (15.10,0.12);

\fill[becfill] (0.16,0.38) rectangle (0.48,0.66);
\draw[becink,line width=0.9pt] (0.16,0.38) rectangle (0.48,0.66);
\node[anchor=west,font=\fontsize{5.9pt}{6.8pt}\selectfont,inner sep=0pt] at (0.58,0.52)
  {\textbf{\textcolor{becink}{Certified wedge}} (Thms.~\ref{thm:uniform}--\ref{thm:limits})};

\draw[optink,line width=1.6pt] (4.72,0.52) -- (5.06,0.52);
\node[anchor=west,font=\fontsize{5.9pt}{6.8pt}\selectfont,inner sep=0pt] at (5.16,0.52)
  {\textbf{\textcolor{optink}{\(\rho=1,\,\Tdim=g^2/2\)}} (Thms.~\ref{thm:limits}--\ref{thm:bulk-optical})};

\fill[linknavy] (9.55,0.52) circle (2.6pt);
\node[anchor=west,font=\fontsize{5.9pt}{6.8pt}\selectfont,inner sep=0pt] at (9.70,0.52)
  {\textbf{\textcolor{linknavy}{Ideal \((0,0)\)}} (Prop.~\ref{prop:responses})};

\fill[outfill] (12.40,0.38) rectangle (12.72,0.66);
\begin{scope}
  \clip (12.40,0.38) rectangle (12.72,0.66);
  \foreach \k in {12.10,12.24,...,12.80} {
    \draw[subgray!35,line width=0.4pt] (\k,0.34) -- ++(0.38,0.38);
  }
\end{scope}
\draw[subgray!65,thin] (12.40,0.38) rectangle (12.72,0.66);
\node[anchor=west,font=\fontsize{5.9pt}{6.8pt}\selectfont,inner sep=0pt] at (12.82,0.52)
  {\textbf{Unproved exterior}};
\end{tikzpicture}
\caption{Summary of the certified results for the three-dimensional canonical soft-core Bose--Hubbard model~\eqref{eq:intro-H} on all periodic cubic tori \(\Lambda_\ell = (\Z/\ell\Z)^3\) (\(\ell \ge 3\)). \textbf{(a)}~Certified parameter domain \(0 < g = U/t \le 2^{-26}\), \(0 \le \Tdim = k_B\Tphys/t \le 2^{-18} g\rho\) for any filling \(0 < \rho \le 2\), including both the zero-temperature ground state (\(\Tdim = 0\)) and the upper temperature endpoint. The navy curve shows the fixed-positive-temperature unit-filling locus \(\rho = 1\), \(\Tdim = g^2/2\) (vertical position magnified for clarity; for \(g \le 2^{-26}\), \(g^2/2 \le 2^{-27} g \ll 2^{-18} g\)). Hatched regions lie outside the present bounds; the known zero-temperature unit-filling Mott transition \(U_c/t \approx 29.3\)~\cite{cps2007} is indicated solely for physical context. \textbf{(b)}~Uniform lower bounds on \(q_0\), \(\gamm_{xy}/\rho\), \(\Ups_{j,\ell}/(2t\rho)\), and \(D_{j,\ell}/(2\rho)\) relative to their exact \(g = \Tdim = 0\) ideal-gas values (sharpened bounds in Theorem~\ref{thm:uniform}(2) with public rounded bounds in parentheses). \textbf{(c)}~Schematic two-sided optical spectral measure \(\cM_{j,\ell}\) (\(\re\sigma = \pi\dd\cM\)): the zero-frequency Drude atom carries at least \(8\rho/5\) (at least \(80\%\) of the \(f\)-sum rule upper bound \(2\rho\)) and persists with mass at least \(8/5\) in every vague bulk limit at \(\rho = 1\), \(\Tdim = g^2/2\).}
\label{fig:overview}
\end{figure}

In this paper, we establish all four signatures simultaneously for the soft-core canonical Bose--Hubbard model~\eqref{eq:intro-H} on every periodic cubic torus \(\Lambda_\ell = (\Z/\ell\Z)^3\) with \(\ell \ge 3\). Figure~\ref{fig:overview} summarizes our certified parameter domain, quantitative observable windows, and optical spectral weight. Specifically, throughout
\begin{equation}\label{eq:intro-region}
  \ell \ge 3, \qquad 0 < \rho = \frac{N}{\ell^3} \le 2, \qquad
  0 < g = \frac{U}{t} \le 2^{-26}, \qquad 0 \le \Tdim = \frac{k_B \Tphys}{t} \le 2^{-18} g\rho,
\end{equation}
we prove uniformly in \(\ell\), \(N\), all pairs of sites \(x,y \in \Lambda_\ell\), and all coordinate directions \(j \in \{0,1,2\}\) that
\begin{equation}\label{eq:intro-bounds}
  q_0 \ge \frac{4}{5}, \qquad
  \gamm_{xy} \ge \frac{3\rho}{5}, \qquad
  2\rho \ge D_{j,\ell} \ge \frac{\Ups_{j,\ell}}{t} \ge \frac{8\rho}{5},
\end{equation}
together with sharpened constants \(q_0 \ge 83/100\), \(\gamm_{xy} \ge 33\rho/50\), and \(\Ups_{j,\ell}/t \ge 161\rho/100\) on the exact same domain (Theorem~\ref{thm:uniform}). Compared against the exact noninteracting ground state \(g = \Tdim = 0\), where \(q_0 = 1\), \(\gamm_{xy} = \rho\), and \(D_{j,\ell} = \Ups_{j,\ell}/t = 2\rho\) (Proposition~\ref{prop:responses}), our lower bounds retain more than \(80\%\) of the ideal condensate fraction, stiffness, and Drude weight across arbitrarily large volumes.

Because~\eqref{eq:intro-bounds} is uniform in \(\ell \ge 3\) with no parity condition, sending \(\ell \to \infty\) through \emph{all} integers immediately yields bulk thermodynamic bounds both for arbitrary fixed target density \(\rho_* \in (0,2]\) (using upward rounding \(N_\ell = \lceil \rho_*\ell^3\rceil\) so that \(\rho_\ell \to \rho_*\) without violating the upper temperature endpoint) and at exact commensurate unit filling \(N_\ell = \ell^3\) with fixed strictly positive temperature \(\Tdim = g^2/2 > 0\) (Theorem~\ref{thm:limits}). In the same unit-filling fixed-temperature limit, taking the finite-volume optical conductivity boundary limit \(\eta \downarrow 0\) first and then sending \(\ell \to \infty\), the optical measures admit a vaguely convergent subsequence and \emph{every} vague subsequential limit \(\nu\) retains a zero-frequency Drude atom \(\nu(\{0\}) \ge 8/5\) (Theorem~\ref{thm:bulk-optical}).

\subsection{Proof overview}\label{subsec:overview}

The central analytical obstacle is keeping the lower bounds on \(q_0\) and \(\Ups_{j,\ell}/t\) independent of the box side \(\ell\) at fixed density and fixed positive temperature. Introducing the interaction energy density scale \(u = g\rho\), the healing (correlation) length \(h = u^{-1/2}\), and the correlation-volume particle number \(B_* = \rho h^3 = h/g\), the parameter domain~\eqref{eq:intro-region} enforces \(h \ge 5700\), \(B_* \ge 3.8 \times 10^{11}\), and (for \(\Tdim > 0\)) inverse temperature \(\beta = \Tdim^{-1} \ge 2^{18} h^2\). The argument bifurcates cleanly at \(\ell = 800 h\):

\begin{itemize}
  \item \emph{Small-box regime (\(\ell \le 800 h\), Section~\ref{sec:smallbox}).}
    Using a cube-occupation weight \(\min(1, C/N_Q)\) (defined to be \(0\) when \(N_Q = 0\)) in the local contact lower bound accommodates arbitrarily large site occupations \(n_x\), allowing an average over translated Neumann cubes and explicit cosine-basis shell sums to control the total kinetic excess \(\Kkin \le 4 g^2\rho N\). Because \(\ell^2 g \le h^2/100\) below the crossover, direct finite-torus path estimates and periodic coordinate-line resistance bounds close both \(q_0 \ge 83/100\) and \(\Ups_{j,\ell}/t \ge 161\rho/100\) directly.
  \item \emph{Large-box regime (\(\ell \ge 800 h\), Sections~\ref{sec:reserves}--\ref{sec:multiscale}).}
    The small-box per-particle upper bound \(\ell^2 \Kkin / N \le 4 g^2\rho\ell^2\) grows quadratically with \(\ell\) and becomes useless for large boxes. Instead, we establish uniform canonical free-energy increments across adjacent particle-number sectors, derive a uniform one-site density cap \(\langle n_x\rangle_w \le 1.01\rho\) under weak external potentials, and prove simultaneous exponential lower-tail bounds on separated particle reserves without assuming spatial independence. Using a discrete-mesh Lie product limit for the interacting path trace, four-arc pinned bridges around an interior imaginary-time slice isolate large hereditary pools of marked particles whose simultaneous depletion and half-bridge excess-contact moments decay exponentially in the number of separated regions.
  \item \emph{Multiscale role exchange and configuration-space circulation (Section~\ref{sec:multiscale}).}
    Partitioning each torus axis into \(m = 8\lceil \ell/(2h)\rceil\) mesoscopic cells of width \(r_{\mathrm{cell}}\) or \(r_{\mathrm{cell}} + 1\) (\(\approx h/4\), accommodating odd \(\ell\) without discarding sites), we select one marked label per traversed adjacent-cell mark and cycle particle roles along random multiscale paths equipped with periodic Lipschitz detours around depleted blocks. In the two-dimensional transverse slice, quadrupling the transverse width per eightfold longitudinal scale gives a geometric collision series of ratio \(8/4^2 = 1/2\), keeping the paired second moment bounded uniformly in the path length. Applying this transport to open paths at \(s = \beta/2\) with exact antisymmetric endpoint cancellation yields \(q_0 \ge 83/100\), and a translation-invariant Gram inequality immediately gives \(\gamm_{xy} \ge (2q_0 - 1)\rho \ge 33\rho/50\). Applying it to once-winding paths, linearly interpolating across nonuniform cells, and symmetrizing over particle labels yields a pointwise divergence-free configuration-space current whose insertion into a two-time variational action inequality (Section~\ref{sec:foundations}) gives \(\Ups_{j,\ell}/t \ge 161\rho/100\). Fixed-volume cooling (\(\beta \to \infty\)) transfers all bounds to \(\Tdim = 0\) without needing a volume-uniform spectral gap.
\end{itemize}

\subsection{Prior work and organization}\label{subsec:lit-org}

\paragraph{Lattice Bose--Hubbard results.}
In units \(t = 1\), Goel's lattice Hamiltonian in~\cite{goelbh} differs from~\eqref{eq:intro-H} by \(6N\). For any \(g_0 > 0\), Theorems~A and~A\(^{\prime}\) of~\cite{goelbh} establish a positive condensate fraction and a lower bound on the cell-averaged one-body density matrix uniformly for \(g \ge g_0\) up to the hard-core limit, at sufficiently small reference density \(r\) (\(r/2 \le N/V \le 2r\), \(\Tdim \le r/\log(1/r)\)) and side length \(\ell\) above a threshold depending on \(r\) and \(g_0\). Thus there is overlap with our weak-repulsion regime at low filling, whereas Theorem~\ref{thm:uniform} restricts to \(0 < g \le 2^{-26}\) and yields explicit pointwise, stiffness, and Drude-weight bounds across the full density range \(0 < N/V \le 2\) (including exact unit filling \(N = V\)) and every integer \(\ell \ge 3\).

In the grand-canonical ensemble, Sankovich~\cite{sank2013,sank2018} studies weak-coupling condensation at small nonnegative chemical potential above the band minimum via local Gaussian domination. Among recent preprints, Goel's Corollary~8.1~\cite{goelbh} bounds the grand-canonical condensate density from below at small positive chemical potential above the band minimum and low positive temperature, matching the condensation hypothesis under which D'Ambrosio's Theorem~2(a)~\cite{da2026} derives a positive lower limit for the static transverse stiffness (including the uniform twist) in the grand-canonical Bose--Hubbard model. Because grand-canonical sums mix all particle numbers, such results do not isolate a fixed canonical sector such as \(N = V\) or bound the optical Drude weight directly; here we bound both condensation and Peierls curvature directly at fixed \(N\) without assuming equivalence of ensembles.

\paragraph{Hard-core models and continuum path methods.}
For hard-core bosons at half filling on even bipartite lattices, the spin-\(1/2\) XY correspondence links condensation to reflection positivity and infrared bounds at positive temperature~\cite{dls1978}, in the ground state~\cite{kls1988}, and with staggered potentials~\cite{alssy2004}; soft-core occupancy, unit filling, and odd side lengths lie outside that symmetry. In the continuum, Gross--Pitaevskii analyses establish condensation and superfluidity in a trapped dilute scaling limit~\cite{ls2002,lssy2005,lsy2002}. Most closely related to our large-box proof method is the fixed-interaction, fixed-density path-integral comparison for dilute continuum Bose gases~\cite{oaibec}. Our large-box argument adapts related local reserve control and random-path resampling to the discrete cubic lattice, bounding heat-kernel overlaps for BEC and constructing a pointwise divergence-free configuration-space current for the two-time variational stiffness bound. All estimates needed here are proved self-contained within the canonical lattice model, with no external analytical or numerical result assumed as input.

Section~\ref{sec:model} defines the microscopic operators, canonical states, stiffness, and optical measures and states all main results (Propositions~\ref{prop:model}--\ref{prop:responses}, Theorems~\ref{thm:uniform}--\ref{thm:bulk-optical}, and Remark~\ref{rem:scope}). Section~\ref{sec:foundations} proves the equilibrium, linear-response, cooling, and ideal-gas properties together with the two-time configuration-space action inequality. Section~\ref{sec:smallbox} establishes global kinetic control and closes the small-box regime \(\ell \le 800 h\). Section~\ref{sec:reserves} develops local density caps, discrete-mesh path traces, and simultaneous reserve bounds for \(\ell \ge 800 h\). Section~\ref{sec:multiscale} carries out the multiscale role-exchange construction, derives the condensate, ODLRO, and stiffness lower bounds, and completes the zero-temperature, thermodynamic, and bulk optical limits. Section~\ref{sec:discussion} summarizes the unit-filling implications, experimental probes, and open problems. All seventeen public theorems have been formally proved from first principles in Lean~4.36.0~\cite{lean4,mathlib} and verified independently by Lean's default kernel and \code{con-ron}. The standalone formalization \code{cubic-bose-hubbard-bec-lean} is publicly available on GitHub (\url{https://github.com/takkyu2/cubic-bose-hubbard-bec-lean}) and archived on Zenodo (\url{https://doi.org/10.5281/zenodo.25576090}); Appendix~\ref{app:verification} records the exact concordance table and local verification record.

%% file: model.tex
\section{Model and Main Results}\label{sec:model}

Throughout the paper, the side length of the periodic simple cubic torus is an arbitrary integer \(\ell \ge 3\). To align directly with the accompanying Lean formalization (Appendix~\ref{app:verification}), where natural parameters start at \(0\), we occasionally write \(\ell = L + 3\) with \(L \in \Nat = \{0, 1, 2, \dots\}\). All physical constants appearing in the theorems are exact rational numbers.

\subsection{Lattice and Hamiltonian}\label{subsec:model-def}

Let \(\Lambda_\ell = (\Z/\ell\Z)^3\) denote the three-dimensional periodic cubic lattice of volume \(V = \abs{\Lambda_\ell} = \ell^3\), with coordinate axes \(j \in \{0,1,2\}\) and unit basis steps \(e_j \in \Lambda_\ell\) having \(1 \pmod \ell\) in component \(j\) and \(0\) elsewhere. Because \(\ell \ge 3\), every step \(e_j\) is nonzero and \(e_j \ne -e_k\) for all \(j,k\), so the undirected nearest-neighbor bonds \(\{x, x + e_j\}\) (\(x \in \Lambda_\ell\), \(j \in \{0,1,2\}\)) are pairwise distinct and each undirected bond of the simple cubic torus is counted exactly once.

For any particle number \(N \in \Nat\), write \(\rho = N/V\) for the particle density. Let \(\Lambda_\ell^N\) be the space of labelled \(N\)-particle configurations \(Y = (Y_1, \dots, Y_N)\) and let \(\cF_{\ell,N} = \mathrm{Sym}^N(\Lambda_\ell)\) be the set of unordered multisets \(M\) of \(N\) lattice sites, with local occupation numbers \(n_x(M) \in \{0, 1, \dots, N\}\) satisfying \(\sum_{x \in \Lambda_\ell} n_x(M) = N\). No upper cutoff is placed on \(n_x(M)\): every site may host up to all \(N\) bosons. Write \(\mathrm{pack}(Y) \in \cF_{\ell,N}\) for the multiset of sites in \(Y\) and \(\mathrm{copies}(M) = \abs{\{Y \in \Lambda_\ell^N : \mathrm{pack}(Y) = M\}} = N! / \prod_{x \in \Lambda_\ell} n_x(M)!\). Define the real \(\Lambda_\ell^N \times \cF_{\ell,N}\) matrix \(B\) by
\begin{equation}\label{eq:B-def}
  B_{Y,M} = \begin{cases}
    \mathrm{copies}(M)^{-1/2}, & \text{if } \mathrm{pack}(Y) = M,\\
    0, & \text{otherwise.}
  \end{cases}
\end{equation}
Compressing the sum of single-particle matrix units on labelled tensors onto \(\cF_{\ell,N}\) yields the real one-body transfer matrices
\begin{equation}\label{eq:hop-def}
  \mathrm{hop}_N(x,y) = B^{\mathsf T} \left(\sum_{i=1}^N \lvert x\rangle_i \langle y\rvert_i\right) B
  \in \R^{\cF_{\ell,N} \times \cF_{\ell,N}}
  \qquad (x, y \in \Lambda_\ell),
\end{equation}
and between adjacent particle-number sectors the real rectangular annihilation matrices \(b_x \in \R^{\cF_{\ell,N} \times \cF_{\ell,N+1}}\) are defined by
\begin{equation}\label{eq:ann-def}
  (b_x)_{M, M'} = \begin{cases}
    \sqrt{n_x(M) + 1}, & \text{if } M' = M \cup \{x\},\\
    0, & \text{otherwise.}
  \end{cases}
\end{equation}
Along each axis \(j \in \{0,1,2\}\), define the forward hopping sum, the diamagnetic kinetic operator, and the real skew-symmetric current matrix by
\begin{equation}\label{eq:cur-def}
  K^+_j = \sum_{x \in \Lambda_\ell} \mathrm{hop}_N(x, x + e_j), \qquad
  \Kdia_j = K^+_j + (K^+_j)^{\mathsf T}, \qquad
  S_j = (K^+_j)^{\mathsf T} - K^+_j.
\end{equation}
Then \(J_j = \ii S_j\) is the Hermitian spatially uniform current operator along axis \(j\). Writing \(\mathrm{pairs}(M) = \frac{1}{2}\sum_{x \in \Lambda_\ell} n_x(M)(n_x(M) - 1)\) for the number of on-site particle pairs, the dimensionless and physical canonical Bose--Hubbard Hamiltonians for hopping \(t > 0\) and on-site repulsion \(U \in \R\) (with \(g = U/t\)) are
\begin{equation}\label{eq:H-def}
  H = \diag\bigl(g\,\mathrm{pairs}(M)\bigr) - \sum_{j=0}^{2} \Kdia_j, \qquad
  \Hphys = t H = -t \sum_{j=0}^{2} \Kdia_j + \frac{U}{2} \sum_{x \in \Lambda_\ell} n_x(n_x - 1).
\end{equation}

\subsection{Equilibrium states and observables}\label{subsec:obs-def}

Because \(H\) is real symmetric, it admits a real orthonormal eigenbasis \(U_{\mathrm{eig}}\) (whose columns are eigenvectors of \(H\)) with real eigenvalues \(\{E_i\}_{i \in \cF_{\ell,N}}\). At dimensionless temperature \(\Tdim = k_B \Tphys/t \ge 0\), define the spectral weights
\begin{equation}\label{eq:prob-def}
  p_i(\Tdim) = \frac{f_i(\Tdim)}{\sum_k f_k(\Tdim)}, \qquad
  f_i(\Tdim) = \begin{cases}
    \ind_{\{\forall k,\, E_i \le E_k\}}, & \text{if } \Tdim = 0,\\
    \ee^{-E_i/\Tdim}, & \text{if } \Tdim > 0,
  \end{cases}
\end{equation}
and the canonical equilibrium density matrix \(P_{\ell,N}(g,\Tdim) = U_{\mathrm{eig}} \diag(p(\Tdim)) U_{\mathrm{eig}}^{\mathsf T}\). For any real matrix \(A\) on \(\cF_{\ell,N}\), we write \(\langle A\rangle = \Tr(P_{\ell,N}(g,\Tdim) A)\). For every \(N \in \Nat\), define the one-body density matrix and zero-momentum condensate fraction by
\begin{equation}\label{eq:gamma-q-def}
  \gamm_{xy} = \langle \mathrm{hop}_N(x,y) \rangle = \langle b_x^\dagger b_y \rangle, \qquad
  q_0 = \begin{cases}
    \dfrac{1}{V N} \displaystyle\sum_{x, y \in \Lambda_\ell} \gamm_{xy} = \dfrac{\ip{u_0}{\gamm u_0}}{N}, & \text{if } N > 0,\\[6pt]
    0, & \text{if } N = 0,
  \end{cases}
\end{equation}
where \(u_0(x) = V^{-1/2}\) is the normalized constant (\(k = 0\)) single-particle orbital (in the vacuum sector \(N = 0\), \(\gamm = 0\) and \(q_0 = 0\) match Lean's division convention \(0/0 = 0\)).

To define the superfluid stiffness, thread a total Peierls phase twist \(\phi \in \R\) around the torus along axis \(j\), assigning phase \(a = \phi/\ell\) to each bond along \(j\):
\begin{equation}\label{eq:twist-def}
  H_{\mathrm{tw},j}(a) = H + (1 - \cos a)\Kdia_j + \ii\sin(a)\,S_j
  = H - \bigl[(\ee^{\ii a} - 1)K^+_j + (\ee^{-\ii a} - 1)(K^+_j)^{\mathsf T}\bigr].
\end{equation}
For any Hermitian matrix \(A\) on \(\cF_{\ell,N}\), let \(F(\Tdim, A)\) be its lowest complex Rayleigh quotient if \(\Tdim = 0\) and \(-\Tdim \log \re \Tr(\ee^{-A/\Tdim})\) if \(\Tdim > 0\). Setting \(\Fphys(\phi) = t\, F(\Tdim, H_{\mathrm{tw},j}(\phi/\ell))\), the physical superfluid stiffness (helicity modulus) is
\begin{equation}\label{eq:ups-def}
  \Ups_{j,\ell} = \frac{\ell^2}{V} \Fphys''(0).
\end{equation}

For optical transport, let \(\widetilde S = U_{\mathrm{eig}}^{\mathsf T} S_j U_{\mathrm{eig}}\) be the real skew-symmetric current matrix in the energy eigenbasis (so \(\abs{(J_j)_{ik}}^2 = \widetilde S_{ik}^2\)) and define the transition frequencies \(\omega_{ik} = E_k - E_i\) and off-diagonal transition weights (in hopping units, \(\hbar = 1\), unit charge)
\begin{equation}\label{eq:line-def}
  b_{ik} = \begin{cases}
    0, & \text{if } E_i = E_k,\\[2pt]
    \dfrac{p_i - p_k}{V(E_k - E_i)} \widetilde S_{ik}^2, & \text{if } E_i \ne E_k.
  \end{cases}
\end{equation}
The dimensionless Drude weight \(D_{j,\ell}\), the two-sided optical spectral measure \(\cM_{j,\ell}\) on \(\R\), and the spatially uniform complex optical conductivity \(\sigma_{j,\ell}(z)\) on the upper half-plane \(\im z > 0\) are defined by
\begin{align}
  D_{j,\ell} &= \frac{\langle \Kdia_j \rangle}{V} - \sum_{i,k} b_{ik}, \label{eq:drude-def}\\
  \cM_{j,\ell} &= D_{j,\ell}\,\delta_0 + \sum_{i,k} b_{ik}\,\delta_{\omega_{ik}}, \label{eq:opt-meas-def}\\
  \sigma_{j,\ell}(z) &= \frac{\ii}{z} \left(
    \frac{\langle \Kdia_j \rangle}{V}
    + \frac{1}{V} \sum_{i,k} \frac{(p_i - p_k)\widetilde S_{ik}^2}{z - \omega_{ik}}
  \right). \label{eq:cond-def}
\end{align}
Note that the sums in~\eqref{eq:drude-def}--\eqref{eq:cond-def} run over all ordered pairs \((i,k) \in \cF_{\ell,N}^2\) and omit equal-energy pairs (\(E_i = E_k\)) automatically. A sequence of Borel measures \((\mu_n)_{n \ge 0}\) on \(\R\) converges \emph{vaguely} to a finite Borel measure \(\nu\) if \(\int_\R f \dd\mu_n \to \int_\R f \dd\nu\) for every compactly supported continuous real function \(f \in C_c(\R,\R)\).

\subsection{Main results}\label{subsec:main-results}

We group the seventeen Lean-verified public theorems into two foundational propositions and three main theorems. Table~\ref{tab:scales} collects the key parameters, scales, and quantitative bounds.

\begin{proposition}[Microscopic model, canonical equilibrium, and one-body structure]\label{prop:model}
Let \(\ell \ge 3\), \(N \in \Nat\), \(t > 0\), \(U \in \R\), \(g = U/t\), and \(\Tdim \ge 0\) (in Lean, \code{canonical} and \code{peierls} hold for arbitrary real \(t\), while we restrict to physical hopping \(t > 0\) throughout).
\begin{enumerate}
  \item \emph{Symmetric Fock sector (\code{nonvacuity}):} \(\abs{\Lambda_\ell} = \ell^3\), \(\cF_{\ell,N}\) is nonempty with cardinality \(\binom{\ell^3 + N - 1}{N}\), every \(M \in \cF_{\ell,N}\) satisfies \(\sum_x n_x(M) = N\), for every \(x \in \Lambda_\ell\) there exists \(M\) with \(n_x(M) = N\), and the complexification of \(B\) is an isometry (\(B^{\dagger} B = \Id\)) whose image is the full permutation-invariant subspace of \(\C^{\Lambda_\ell^N}\).
  \item \emph{Cubic Bose--Hubbard operators and CCR (\code{cubic_model}):} every step \(e_j\) is nonzero and every undirected cubic-torus bond is counted once; \(\Hphys\) agrees with~\eqref{eq:H-def}; and for all \(x, y \in \Lambda_\ell\),
  \[
  \begin{aligned}
    \mathrm{hop}_N(x,x) &= \diag(n_x), &
    b_x^{\mathsf T} b_y &= \mathrm{hop}_{N+1}(x,y),\\
    b_x b_y^{\mathsf T} &= \mathrm{hop}_N(y,x) + \delta_{xy}\Id, &
    b_x b_y &= b_y b_x,
  \end{aligned}
  \]
  acting between the appropriate adjacent sectors \(\cF_{\ell,N}\), \(\cF_{\ell,N+1}\), and \(\cF_{\ell,N+2}\).
  \item \emph{Canonical state and simple positive ground state (\code{canonical}, \code{ground_state}):} \(P_{\ell,N}(g,\Tdim)\) is positive semidefinite with \(\Tr P_{\ell,N}(g,\Tdim) = 1\) and strictly positive matrix entries in the occupation basis. For \(\Tdim > 0\), \(Z = \Tr(\ee^{-H/\Tdim}) > 0\), \(P_{\ell,N}(g,\Tdim) = Z^{-1}\ee^{-H/\Tdim}\), and \(\Fphys(0) = -t\Tdim\log Z\). At \(\Tdim = 0\), there exist \(e_0 \in \R\) and a real unit eigenvector \(v \in \R^{\cF_{\ell,N}}\) with \(v(M) > 0\) for all \(M\) such that \(Hv = e_0 v\), \(e_0 = F(0, H_{\mathrm{tw},j}(0))\) minimizes the complex Rayleigh quotient of \(H\), the complex eigenspace \(\ker(H - e_0\Id)\) is one-dimensional (spanned by \(v\)), and \(P_{\ell,N}(g,0) = v v^{\mathsf T}\).
  \item \emph{One-body density matrix (\code{one_body}):} if \(N > 0\), then \(\gamm\) is positive semidefinite with \(\Tr \gamm = N\), diagonal \(\gamm_{xx} = \rho\), strictly positive entries \(0 < \gamm_{xy} \le \rho\), and translation invariance \(\gamm_{x+a,y+a} = \gamm_{xy}\). Moreover, \(q_0 \in [0,1]\) equals \(\ip{u_0}{\gamm u_0}/N\), and \(N q_0\) is the largest eigenvalue of \(\gamm\) over \(\C^{\Lambda_\ell}\): \(\re\ip{w}{\gamm w} \le N q_0 \norm{w}_2^2\) for all \(w \in \C^{\Lambda_\ell}\).
\end{enumerate}
\end{proposition}

\begin{proposition}[Peierls twist, optical conductivity, cooling, and ideal gas]\label{prop:responses}
Let \(\ell \ge 3\), \(N \in \Nat\), \(t > 0\), \(U \in \R\), \(g = U/t\), \(\Tdim \ge 0\), and \(j \in \{0,1,2\}\).
\begin{enumerate}
  \item \emph{Peierls differentiability (\code{peierls}):} for all \(a \in \R\), \(H_{\mathrm{tw},j}(a)\) is Hermitian, satisfies~\eqref{eq:twist-def}, and has strictly positive real partition trace \(\Tr(\ee^{-H_{\mathrm{tw},j}(a)/\Tdim}) > 0\) (for \(\Tdim > 0\); at \(\Tdim = 0\) Lean's convention \(0^{-1} = 0\) makes the formal exponential equal to \(\Id\)); \(H_{\mathrm{tw},j}'(0) = \ii S_j = J_j\) and \(H_{\mathrm{tw},j}''(0) = \Kdia_j\); and \(\Fphys(\phi)\) satisfies \(\Fphys'(0) = 0\) with \(\Fphys'\) differentiable at \(\phi = 0\).
  \item \emph{Stiffness vs.\ Drude weight (\code{responses}):}
  \begin{equation}\label{eq:chain-basic}
    0 \le \frac{\Ups_{j,\ell}}{t} \le D_{j,\ell} \le 2\rho.
  \end{equation}
  At \(\Tdim = 0\), \(D_{j,\ell} = \Ups_{j,\ell}/t\) exactly; for \(\Tdim > 0\),
  \begin{equation}\label{eq:drude-ups-gap}
    D_{j,\ell} - \frac{\Ups_{j,\ell}}{t}
    = \frac{1}{V\Tdim} \sum_{\substack{i,k\\ E_i = E_k}} p_i(\Tdim)\,\abs{(J_j)_{ik}}^2 \ge 0.
  \end{equation}
  \item \emph{Optical measure and Kubo linear response (\code{optics}, \code{linear_response}):} \(D_{j,\ell} \ge 0\), \(b_{ik} \ge 0\), \(\cM_{j,\ell}(\{0\}) = D_{j,\ell}\), and \(\cM_{j,\ell}(\R) = \langle \Kdia_j\rangle / V \le 2\rho\). For every \(z \in \C\) with \(\im z > 0\), the linearized von Neumann equation
  \begin{equation}\label{eq:von-neumann}
    z R = [H, R] + [J_j, P_{\ell,N}(g,\Tdim)]
  \end{equation}
  has a unique solution \(R \in \C^{\cF_{\ell,N} \times \cF_{\ell,N}}\), and the conductivity obeys both the trace formula and the Cauchy representation
  \begin{equation}\label{eq:cauchy-rep}
    \sigma_{j,\ell}(z)
    = \frac{\ii}{z}\frac{\langle \Kdia_j\rangle + \Tr(J_j R)}{V}
    = \int_\R \frac{\ii}{z - \omega}\dd\cM_{j,\ell}(\omega).
  \end{equation}
  Consequently, \(\lim_{\eta \downarrow 0} \eta\,\sigma_{j,\ell}(\ii\eta) = D_{j,\ell}\), and for every \(f \in C_c(\R,\R)\),
  \begin{equation}\label{eq:dist-boundary}
    \lim_{\eta \downarrow 0} \int_\R f(\omega)\,\re\sigma_{j,\ell}(\omega + \ii\eta)\dd\omega
    = \pi \int_\R f(\omega)\dd\cM_{j,\ell}(\omega).
  \end{equation}
  \item \emph{Fixed-volume cooling (\code{cooling}):} at fixed \((\ell, N, t, U, j)\), as \(\beta = \Tdim^{-1} \to \infty\), each of \(q_0\), \(\gamm_{xy}\), \(\Ups_{j,\ell}/t\), and \(D_{j,\ell}\) converges to its exact \(\Tdim = 0\) value.
  \item \emph{Ideal Bose gas (\code{ideal}):} at \(g = 0\) and \(\Tdim = 0\) with \(N > 0\), the ground-state energy is \(-6N\) (in units of \(t\)), \(q_0 = 1\), \(\gamm_{xy} = \rho\) for all \(x,y \in \Lambda_\ell\), and \(D_{j,\ell} = \Ups_{j,\ell}/t = 2\rho\).
\end{enumerate}
\end{proposition}

\begin{table}[t]
\centering\footnotesize
\caption{Parameters, internal length scales, and certified bounds for the 3D canonical Bose--Hubbard model across all integer side lengths \(\ell \ge 3\).}
\label{tab:scales}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{4.6cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Quantity & Definition / Domain & Certified value or role in proof\\
\midrule
Lattice & \(\Lambda_\ell = (\Z/\ell\Z)^3\), \(V = \ell^3\) & All integer side lengths \(\ell \ge 3\) (odd and even); no upper volume cap\\
Filling & \(\rho = N/V\) & \(0 < \rho \le 2\); includes exact unit filling \(\rho = 1\) (\(N = \ell^3\))\\
Coupling & \(g = U/t\) & \(0 < g \le 2^{-26}\) (\(\approx 1.49 \times 10^{-8}\)); ideal gas at \(g = \Tdim = 0\)\\
Temperature & \(\Tdim = k_B \Tphys/t\) & \(0 \le \Tdim \le 2^{-18} g\rho\) (\(\beta \ge 2^{18} h^2\) for \(\Tdim > 0\)); unit-filling curve \(\Tdim = g^2/2\)\\
Healing scales & \(u = g\rho,\; h = u^{-1/2},\; B_* = \rho h^3\) & \(h \ge 5700\), \(B_* \ge 3.8 \times 10^{11}\); regime split at \(\ell = 800 h\)\\
Condensate \(q_0\) & \(\ip{u_0}{\gamm u_0}/N\) & \(q_0 \ge 83/100\) (\(\ge 4/5\) in public bounds); ideal value \(1\)\\
ODLRO \(\gamm_{xy}\) & \(\langle b_x^\dagger b_y\rangle\) (\(\forall x, y \in \Lambda_\ell\)) & \(\gamm_{xy} \ge 33\rho/50\) (\(\ge 3\rho/5\)); ideal value \(\rho\)\\
Stiffness \& Drude & \(\Ups_{j,\ell}/t,\; D_{j,\ell}\) (\(\forall j \in \{0,1,2\}\)) & \(2\rho \ge D_{j,\ell} \ge \Ups_{j,\ell}/t \ge 161\rho/100\) (\(\ge 8\rho/5\)); ideal value \(2\rho\)\\
\bottomrule
\end{tabularx}
\end{table}

\begin{theorem}[Uniform finite-volume BEC, ODLRO, stiffness, and Drude weight]\label{thm:uniform}
Let \(\ell \ge 3\), \(N \in \Nat\), \(t > 0\), \(U \in \R\), and \(\Tdim \in \R\) satisfy
\[
  0 < \rho = \frac{N}{\ell^3} \le 2, \qquad
  0 < g = \frac{U}{t} \le 2^{-26}, \qquad
  0 \le \Tdim \le 2^{-18} g\rho.
\]
\begin{enumerate}
  \item \emph{Public uniform bounds (\code{uniform_order}):} for all sites \(x, y \in \Lambda_\ell\) and every axis \(j \in \{0,1,2\}\),
  \begin{equation}\label{eq:thm-uniform}
    q_0 \ge \frac{4}{5}, \qquad
    \gamm_{xy} \ge \frac{3\rho}{5}, \qquad
    \frac{8\rho}{5} \le \frac{\Ups_{j,\ell}}{t} \le D_{j,\ell} \le 2\rho.
  \end{equation}
  \item \emph{Sharpened quantitative bounds (\code{quantitative}):} on the exact same parameter domain,
  \begin{equation}\label{eq:thm-quant}
    q_0 \ge \frac{83}{100}, \qquad
    \gamm_{xy} \ge \frac{33\rho}{50}, \qquad
    \frac{\Ups_{j,\ell}}{t} \ge \frac{161\rho}{100}.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{theorem}[Thermodynamic limits at arbitrary fixed density and exact unit filling]\label{thm:limits}
Fix \(t > 0\) and \(0 < g \le 2^{-26}\), and let \((x_\ell)_{\ell \ge 3}\), \((y_\ell)_{\ell \ge 3}\) be arbitrary sequences of lattice sites \(x_\ell, y_\ell \in \Lambda_\ell\) (for example, at diverging separation) and \((j_\ell)_{\ell \ge 3}\) an arbitrary sequence of axes \(j_\ell \in \{0,1,2\}\).
\begin{enumerate}
  \item \emph{Arbitrary fixed target density (\code{density_limit}):} fix \(\rho_* \in (0,2]\) and \(0 \le \Tdim \le 2^{-18} g \rho_*\), and choose \(N_\ell = \lceil \rho_* \ell^3 \rceil\). Writing \(\rho_\ell = N_\ell/\ell^3\), \(S_\ell = \Ups_{j_\ell,\ell}/t\), and \(D_\ell = D_{j_\ell,\ell}\) at \((N_\ell, g, \Tdim)\), we have \(\lim_{\ell \to \infty} \rho_\ell = \rho_*\) and
  \[
    \liminf_{\ell\to\infty} q_0 \ge \frac{4}{5}, \qquad
    \liminf_{\ell\to\infty} \gamm_{x_\ell y_\ell} \ge \frac{3\rho_*}{5}, \qquad
    \frac{8\rho_*}{5} \le \liminf_{\ell\to\infty} S_\ell \le \liminf_{\ell\to\infty} D_\ell, \qquad
    \limsup_{\ell\to\infty} D_\ell \le 2\rho_*.
  \]
  \item \emph{Exact unit filling at fixed positive temperature (\code{unit_filling}, \code{unit_limit}):} set \(N_\ell = \ell^3\) (so \(\rho_\ell = 1\) identically) and fix the strictly positive temperature \(\Tdim = g^2/2 > 0\). Then the finite-volume bounds \(q_0 \ge 4/5\), \(\gamm_{xy} \ge 3/5\), and \(8/5 \le \Ups_{j,\ell}/t \le D_{j,\ell} \le 2\) hold for every integer \(\ell \ge 3\), and along \(\ell \to \infty\),
  \[
    \liminf_{\ell\to\infty} q_0 \ge \frac{4}{5}, \qquad
    \liminf_{\ell\to\infty} \gamm_{x_\ell y_\ell} \ge \frac{3}{5}, \qquad
    \frac{8}{5} \le \liminf_{\ell\to\infty} S_\ell \le \liminf_{\ell\to\infty} D_\ell, \qquad
    \limsup_{\ell\to\infty} D_\ell \le 2.
  \]
\end{enumerate}
\end{theorem}

\begin{theorem}[Bulk optical measures and persistence of the Drude atom (\code{bulk_optical})]\label{thm:bulk-optical}
Fix \(0 < g \le 2^{-26}\) and an arbitrary sequence of axes \((j_\ell)_{\ell \ge 3}\). At exact unit filling \(N_\ell = \ell^3\) and fixed strictly positive temperature \(\Tdim = g^2/2 > 0\), let \(\mu_\ell = \cM_{j_\ell,\ell}\) be the finite-volume two-sided optical measure~\eqref{eq:opt-meas-def}. Then:
\begin{enumerate}
  \item There exist a finite Borel measure \(\nu\) on \(\R\) and a strictly increasing sequence of integer side lengths \((\ell_k)_{k \ge 0}\) such that \(\mu_{\ell_k} \to \nu\) vaguely as \(k \to \infty\).
  \item For \emph{every} finite Borel measure \(\nu\) on \(\R\) and every sequence of integer side lengths \((\ell_k)_{k \ge 0}\) (\(\ell_k \ge 3\), not necessarily strictly increasing) along which \(\mu_{\ell_k} \to \nu\) vaguely, the zero-frequency atom persists with mass
  \[
    \nu(\{0\}) \ge \frac{8}{5}.
  \]
\end{enumerate}
\end{theorem}

\begin{remark}[Order of limits and scope boundaries]\label{rem:scope}
In Propositions~\ref{prop:model}--\ref{prop:responses} and Theorems~\ref{thm:uniform}--\ref{thm:bulk-optical}, all Peierls twist derivatives, optical conductivity boundary limits (\(\eta \downarrow 0\)), and zero-temperature cooling limits (\(\beta \to \infty\)) are taken at fixed finite box size \(\ell\) \emph{before} sending \(\ell \to \infty\). The bulk theorems use lower/upper limits and vague subsequential limits and do not assert uniqueness of the infinite-volume equilibrium state or optical measure, do not locate critical temperatures or the Mott transition, do not interchange \(\ell \to \infty\) with \(\eta \downarrow 0\) or \(\beta \to \infty\), and do not determine a pointwise zero-frequency DC limit for the regular (\(\omega \ne 0\)) part of \(\sigma\).
\end{remark}

%% file: foundations.tex
\section{Optical Response and Variational Stiffness}\label{sec:foundations}

In this section we prove Propositions~\ref{prop:model} and~\ref{prop:responses} and derive the two-time configuration-space action inequality that reduces the thermal superfluid stiffness lower bound to constructing a divergence-free configuration-space current at each interior imaginary-time slice.

\subsection{Symmetric sector and Gibbs states}\label{subsec:fock-eq}

\begin{proof}[Proof of Proposition~\ref{prop:model}]
\emph{(1)--(2) Fock space and ladder algebra.}
Since \(\ell = L + 3 \ge 3\), \(\abs{\Lambda_\ell} = \ell^3\) and the multiset space \(\cF_{\ell,N} = \mathrm{Sym}^N(\Lambda_\ell)\) is nonempty (for instance, the constant tuple \(Y \equiv 0\) packs to \(n_0 = N\)) with stars-and-bars cardinality \(\binom{\ell^3 + N - 1}{N}\). Every \(M \in \cF_{\ell,N}\) satisfies \(\sum_x n_x(M) = N\), and placing all \(N\) bosons on any site \(x\) realizes \(n_x(M) = N\). Two distinct multisets \(M \ne M'\) have disjoint preimages under \(\mathrm{pack}\), and each preimage has cardinality \(\mathrm{copies}(M) > 0\); hence the columns of \(B\) in~\eqref{eq:B-def} are real orthonormal (\(B^{\dagger} B = \Id\)), and a complex vector \(f \in \C^{\Lambda_\ell^N}\) lies in the range of \(B\) if and only if \(f(Y \circ \sigma) = f(Y)\) for every permutation \(\sigma \in S_N\).

Because \(\ell \ge 3\), each unit step \(e_j\) satisfies \(e_j \ne 0\) and \(e_j + e_k \ne 0\) in \(\Lambda_\ell\) for all \(j,k \in \{0,1,2\}\), so the pairs \(\{x, x + e_j\}\) enumerate each undirected bond of the cubic torus once. Expanding~\eqref{eq:hop-def} on basis multisets \(M, M'\) shows that \(\mathrm{hop}_N(x,x)\) acts diagonally as multiplication by \(n_x(M)\). Comparing matrix entries of~\eqref{eq:ann-def} on \(\cF_{\ell,N}\) and \(\cF_{\ell,N+1}\) gives
\[
  (b_x^{\mathsf T} b_y)_{M, M'}
  = \sqrt{n_x(M)}\sqrt{n_y(M')}\,\ind_{\{M \setminus \{x\} = M' \setminus \{y\}\}}
  = \mathrm{hop}_{N+1}(x,y)_{M,M'},
\]
while \(b_x b_y^{\mathsf T}\) differs only when \(x = y\) by the extra factor \((n_x(M) + 1) - n_x(M) = 1\), yielding \(b_x b_y^{\mathsf T} = \mathrm{hop}_N(y,x) + \delta_{xy}\Id\), and adding \(x\) then \(y\) commutes with adding \(y\) then \(x\), yielding \(b_x b_y = b_y b_x\) on \(\cF_{\ell,N+2}\).

\emph{(3) Canonical state and simple ground state.}
By definition \(P_{\ell,N}(g,\Tdim) = U_{\mathrm{eig}}\diag(p(\Tdim)) U_{\mathrm{eig}}^{\mathsf T}\) is real symmetric positive semidefinite with \(\Tr P_{\ell,N}(g,\Tdim) = \sum_i p_i(\Tdim) = 1\). For \(\Tdim > 0\), diagonalizing \(H\) identifies \(\ee^{-H/\Tdim} = U_{\mathrm{eig}}\diag(\ee^{-E_i/\Tdim}) U_{\mathrm{eig}}^{\mathsf T}\), so \(Z = \Tr(\ee^{-H/\Tdim}) > 0\), \(P_{\ell,N}(g,\Tdim) = Z^{-1}\ee^{-H/\Tdim}\), and \(\Fphys(0) = -t\Tdim\log Z\).

All off-diagonal entries of \(H\) are nonpositive (coming solely from \(-\sum_j \Kdia_j\)), and the hopping graph on \(\cF_{\ell,N}\) is connected because every particle can step along nearest-neighbor paths on \(\Lambda_\ell\) to any site. Thus the shifted matrix \(M_0 = c_0\Id - H\) (for large \(c_0 > 0\)) is entrywise nonnegative and irreducible. For any real vector \(u\) with \(\norm{u}_2 = 1\), replacing \(u\) by \(\abs{u}\) cannot increase the quadratic form \(\ip{u}{H u}\) (by the Dirichlet-form identity for \(-\sum_j \Kdia_j\)). Together with irreducibility, Perron--Frobenius positivity (proved directly in \code{BH/Equilibrium.lean} via the Dirichlet form and graph connectivity) shows that the lowest eigenvalue \(e_0\) of \(H\) is simple over \(\C\) and admits a real normalized eigenvector \(v\) with \(v(M) > 0\) for all \(M \in \cF_{\ell,N}\). Therefore \(P_{\ell,N}(g,0) = v v^{\mathsf T}\) has strictly positive entries \(v(M)v(M') > 0\); for \(\Tdim > 0\), expanding \(\ee^{\beta(c_0\Id - H)} = \sum_{k=0}^\infty (\beta^k/k!) M_0^k\) shows that every entry of \(\ee^{-\beta H}\) (and hence of \(P_{\ell,N}(g,\Tdim)\)) is strictly positive.

\emph{(4) One-body density matrix and Gram lower bound.}
Since \(\mathrm{hop}_N(x,y) = b_x^{\mathsf T} b_y\) on \(\cF_{\ell,N}\) (\(N \ge 1\)), for any complex vector \(w \in \C^{\Lambda_\ell}\) we have
\[
  \ip{w}{\gamm w} = \Tr\!\left(P_{\ell,N}(g,\Tdim)\Bigl(\sum_x \overline{w_x} b_x^{\mathsf T}\Bigr)\Bigl(\sum_y w_y b_y\Bigr)\right) \ge 0,
\]
so \(\gamm\) is real symmetric positive semidefinite with \(\Tr\gamm = \sum_x \langle n_x\rangle = N\). Lattice translation by any \(a \in \Lambda_\ell\) is a permutation symmetry of \(\cF_{\ell,N}\) commuting with \(H\), hence with \(P_{\ell,N}(g,\Tdim)\), giving \(\gamm_{x+a,y+a} = \gamm_{xy}\) and constant diagonal \(\gamm_{xx} = N/V = \rho\). Because \(P_{\ell,N}(g,\Tdim)\) has strictly positive entries and \(\mathrm{hop}_N(x,y)\) is nonnegative and nonzero for \(N > 0\), every entry satisfies \(\gamm_{xy} > 0\). Since \(\gamm\) is positive semidefinite, there exist vectors \(v_x\) (specifically, the columns of \(P^{1/2}\) compressed via \(b_x\)) such that \(\gamm_{xy} = \ip{v_x}{v_y}\) and \(\norm{v_x}^2 = \rho\). Then \(0 \le \norm{v_x - v_y}^2 = 2(\rho - \gamm_{xy})\) gives \(\gamm_{xy} \le \rho\). Writing \(\bar v = V^{-1}\sum_{z \in \Lambda_\ell} v_z\), translation invariance yields \(\ip{v_x}{\bar v} = \norm{\bar v}^2 = q_0 \rho\), so \(0 \le \norm{v_x - \bar v}^2 = (1 - q_0)\rho\) gives \(q_0 \in [0,1]\). Finally, because \(\gamm\) has strictly positive entries and constant row sum \(N q_0\), for any \(w \in \C^{\Lambda_\ell}\),
\[
  N q_0 \norm{w}_2^2 - \re\ip{w}{\gamm w} = \frac{1}{2} \sum_{x,y \in \Lambda_\ell} \gamm_{xy} \abs{w_x - w_y}^2 \ge 0,
\]
establishing that \(N q_0\) is the largest eigenvalue of \(\gamm\).
\end{proof}

From the same Gram representation \(\gamm_{xy} = \ip{v_x}{v_y}\) with \(\norm{v_x}^2 = \rho\) and \(\ip{v_x}{\bar v} = \norm{\bar v}^2 = q_0\rho\), we immediately obtain the uniform ODLRO transfer lemma used to pass from \(q_0\) to every off-diagonal entry of \(\gamm\):

\begin{lemma}[Translation-invariant Gram lower bound (\code{gamma_lower})]\label{lem:gram-lower}
For all \(\ell \ge 3\), \(N \in \Nat\), \(g \in \R\), \(\Tdim \ge 0\), and every pair of sites \(x, y \in \Lambda_\ell\),
\begin{equation}\label{eq:gamma-lower}
  \gamm_{xy} \ge (2 q_0 - 1)\rho.
\end{equation}
\end{lemma}

\begin{proof}
Expanding the nonnegative squared norm \(\norm{v_x + v_y - 2\bar v}^2 \ge 0\) gives
\begin{align*}
  0 &\le \norm{v_x}^2 + \norm{v_y}^2 + 4\norm{\bar v}^2 + 2\ip{v_x}{v_y} - 4\ip{v_x}{\bar v} - 4\ip{v_y}{\bar v}\\
    &= 2\rho + 4 q_0\rho + 2\gamm_{xy} - 8 q_0\rho
     = 2\bigl(\gamm_{xy} - (2 q_0 - 1)\rho\bigr). \qedhere
\end{align*}
\end{proof}

\subsection{Kubo response, cooling, and the ideal gas}\label{subsec:kubo-cool}

\begin{proof}[Proof of Proposition~\ref{prop:responses}]
\emph{(1)--(2) Peierls derivatives and the static--optical identity.}
Writing \(\ee^{\pm\ii a} = \cos a \pm \ii\sin a\) proves the two equivalent expressions in~\eqref{eq:twist-def}. Since \(H\) and \(\Kdia_j\) are real symmetric while \(S_j\) is real skew-symmetric, \(H_{\mathrm{tw},j}(a)\) is Hermitian for all \(a \in \R\), so its eigenvalues are real and \(\Tr(\ee^{-H_{\mathrm{tw},j}(a)/\Tdim}) > 0\) is real and strictly positive for all \(\Tdim > 0\) (at \(\Tdim = 0\), Lean's convention \(0^{-1} = 0\) makes the formal exponential \(\Id\) with trace \(\abs{\cF_{\ell,N}} > 0\)). Differentiating~\eqref{eq:twist-def} in \(a\) at \(a = 0\) yields \(H_{\mathrm{tw},j}'(0) = \ii S_j = J_j\) and \(H_{\mathrm{tw},j}''(0) = \Kdia_j\).

Let \(f(a) = F(\Tdim, H_{\mathrm{tw},j}(a))\) and denote its second derivative at \(a = 0\) by \(\mathrm{stat}_{j,\ell} = f''(0)\). By the chain rule for \(\Fphys(\phi) = t\, f(\phi/\ell)\), we have \(\Fphys'(0) = (t/\ell) f'(0)\) and \(\Ups_{j,\ell}/t = (\ell^2/V) (1/\ell^2) f''(0) = \mathrm{stat}_{j,\ell}/V\).
\begin{itemize}
  \item At \(\Tdim > 0\) (\(\beta = \Tdim^{-1}\)), Duhamel differentiation of \(\Tr(\ee^{-\beta H_{\mathrm{tw},j}(a)})\) in the zero-twist energy eigenbasis gives \(f'(0) = \langle J_j\rangle = 0\) (since \(\widetilde S\) is real skew-symmetric, its diagonal vanishes) and
  \begin{equation}\label{eq:stat-posT}
    \mathrm{stat}_{j,\ell} = \langle \Kdia_j \rangle
      - \sum_{\substack{i,k\\ E_i \ne E_k}} \frac{p_i - p_k}{E_k - E_i} \widetilde S_{ik}^2
      - \beta \sum_{\substack{i,k\\ E_i = E_k}} p_i \widetilde S_{ik}^2.
  \end{equation}
  \item At \(\Tdim = 0\), simplicity of the lowest eigenvalue \(e_0\) of \(H\) (Proposition~\ref{prop:model}(3)) implies via a rank-one resolvent lift (proved directly in \code{BH/Equilibrium.lean}) that \(f(a)\) is twice differentiable at \(a = 0\) with \(f'(0) = \ip{v}{J_j v} = 0\) and second-order Rayleigh--Schr\"odinger curvature
  \begin{equation}\label{eq:stat-zeroT}
    \mathrm{stat}_{j,\ell} = \langle \Kdia_j \rangle - 2 \sum_{k : E_k > e_0} \frac{\widetilde S_{0k}^2}{E_k - e_0}
    = \langle \Kdia_j \rangle - \sum_{\substack{i,k\\ E_i \ne E_k}} \frac{p_i(0) - p_k(0)}{E_k - E_i} \widetilde S_{ik}^2.
  \end{equation}
\end{itemize}
Dividing~\eqref{eq:stat-posT}--\eqref{eq:stat-zeroT} by \(V\) and comparing with~\eqref{eq:drude-def} immediately yields~\eqref{eq:drude-ups-gap} for \(\Tdim > 0\) and \(D_{j,\ell} = \Ups_{j,\ell}/t\) for \(\Tdim = 0\) (in the terminology of Mukerjee and Shastry~\cite[Eq.~(6)]{ms2008}, \(D_{j,\ell}\) is the adiabatic stiffness and \(\Ups_{j,\ell}/t\) is the isothermal stiffness, expressed here in our two-sided Kubo normalization~\cite{kubo1957}). Nonnegativity \(\mathrm{stat}_{j,\ell} \ge 0\) follows for \(\Tdim > 0\) directly from the nonnegative configuration-space action \(\cC_j \ge 0\) in Proposition~\ref{prop:twotime}(1) below (setting \(\tau_0 = 0\), \(c = 0\), \code{static_nonneg_thermal} in \code{BH/TwoTime.lean}) and passes to \(\Tdim = 0\) via cooling (part (4), \code{static_nonneg}); none of the proofs of Proposition~\ref{prop:twotime}(1) or part (4) depends on \(\mathrm{stat}_{j,\ell} \ge 0\). Meanwhile, since every one-body hop along axis \(j\) has operator norm at most \(1\) on each particle, \(\langle \Kdia_j\rangle \le 2N\); since each off-diagonal transition weight \(b_{ik} \ge 0\) (as the spectral probabilities \(p_i\) are nonincreasing in energy), we obtain \(0 \le \Ups_{j,\ell}/t \le D_{j,\ell} \le \langle \Kdia_j\rangle / V \le 2\rho\), proving~\eqref{eq:chain-basic}.

\emph{(3) Optical measure and linearized von Neumann equation.}
Since \(D_{j,\ell} \ge 0\) and \(b_{ik} \ge 0\) (with \(b_{ik} = 0\) whenever \(\omega_{ik} = 0\)), the measure \(\cM_{j,\ell}\) in~\eqref{eq:opt-meas-def} is a finite nonnegative Borel measure satisfying \(\cM_{j,\ell}(\{0\}) = D_{j,\ell}\) and \(\cM_{j,\ell}(\R) = D_{j,\ell} + \sum_{i,k} b_{ik} = \langle \Kdia_j\rangle/V \le 2\rho\). For \(\im z > 0\), applying the partial-fraction identity
\[
  \frac{1}{z(z - \omega)} = \frac{1}{\omega}\left(\frac{1}{z - \omega} - \frac{1}{z}\right)
  \qquad (\omega \ne 0)
\]
to each \(E_i \ne E_k\) term in~\eqref{eq:cond-def} yields the Cauchy representation in~\eqref{eq:cauchy-rep}. Conjugating the linearized von Neumann equation~\eqref{eq:von-neumann} by \(U_{\mathrm{eig}}\) diagonalizes \(H\) and \(P_{\ell,N}(g,\Tdim)\); entrywise this reads
\[
  \bigl(z - (E_k - E_i)\bigr)\widetilde R_{ki} = (p_i - p_k)(J_j)_{ki}.
\]
Because \(\im z > 0\) keeps \(z - (E_k - E_i) \ne 0\), this equation has a unique solution \(\widetilde R_{ki} = (p_i - p_k)\ii\widetilde S_{ki} / (z - \omega_{ik})\). Using skew-symmetry \(\widetilde S_{ki} = -\widetilde S_{ik}\) gives \((J_j)_{ik}\widetilde R_{ki} = (p_i - p_k)\widetilde S_{ik}^2 / (z - \omega_{ik})\), recovering the trace formula in~\eqref{eq:cauchy-rep}. Setting \(z = \ii\eta\) (\(\eta > 0\)) in the Cauchy integral gives \(\eta\sigma_{j,\ell}(\ii\eta) = D_{j,\ell} + \sum_{i,k} b_{ik}\,\eta/(\eta + \ii\omega_{ik}) \to D_{j,\ell}\) as \(\eta \downarrow 0\). Taking the real part at \(z = \omega + \ii\eta\) produces a finite linear combination of Poisson kernels \(\eta/((\omega - \omega')^2 + \eta^2)\); substituting \(\omega = \omega' + \eta y\) transforms each term to \(\int_\R f(\omega' + \eta y)(1+y^2)^{-1}\dd y\), which is dominated by \(\norm{f}_\infty(1+y^2)^{-1}\) and converges to \(\pi f(\omega')\) as \(\eta \downarrow 0\) by dominated convergence, proving~\eqref{eq:dist-boundary}.

\emph{(4) Fixed-volume cooling.}
Fix \((\ell, N, t, U, j)\) and shift energies relative to the simple ground level \(e_0\). For every excited state \(E_i > e_0\), both \(\ee^{-\beta(E_i - e_0)} \to 0\) and \(\beta\,\ee^{-\beta(E_i - e_0)} \to 0\) as \(\beta \to \infty\), while the unique ground state satisfies \(\widetilde S_{00} = 0\). Hence \(p_i(\beta^{-1}) \to p_i(0)\) for every \(i\), the equal-energy thermal correction in~\eqref{eq:drude-ups-gap} tends to \(0\) without requiring any volume-uniform spectral gap, and all four observables \(q_0\), \(\gamm_{xy}\), \(\Ups_{j,\ell}/t\), and \(D_{j,\ell}\) converge to their \(\Tdim = 0\) values.

\emph{(5) Ideal Bose gas.}
When \(g = 0\), \(H = -\sum_j \Kdia_j\) is a sum of \(N\) noninteracting single-particle lattice Laplacians shifted by \(-6N\). The symmetric vector \(v_0 = B^{\mathsf T}(V^{-N/2}\mathbf 1)\) (whose labelled image \(B v_0 = V^{-N/2}\mathbf 1\) is constant, with occupation-basis entries \(v_0(M) = \sqrt{\mathrm{copies}(M)/V^N}\)) is a strictly positive unit eigenstate of \(H\) with eigenvalue \(-6N\), hence the unique ground state. Direct evaluation gives \(\gamm_{xy} = \rho\), \(q_0 = 1\), \(\langle \Kdia_j\rangle = 2N\), and \(S_j v_0 = 0\) (so every transition weight \(b_{ik}\) vanishes at \(\Tdim = 0\)), yielding \(D_{j,\ell} = \Ups_{j,\ell}/t = 2\rho\).
\end{proof}

\subsection{Two-time action bound and circulation duality}\label{subsec:twotime}

To bound the superfluid stiffness from below at positive temperature \(\beta = \Tdim^{-1} > 0\), we rewrite the static Kubo curvature \(\mathrm{stat}_{j,\ell}\) in~\eqref{eq:stat-posT} as a variational lower bound in labelled configuration space \(\Lambda_\ell^N\). For \(0 < s < \beta\), define the positive labelled heat-kernel column and two-time geometric-mean amplitude
\begin{equation}\label{eq:psi-def}
  v_s^M(Y) = \bigl(B\,\ee^{-s H}\bigr)_{Y,M} > 0, \qquad
  \psi_s^M(Y) = \sqrt{v_s^M(Y)\, v_{\beta - s}^M(Y)} > 0
  \qquad (M \in \cF_{\ell,N},\; Y \in \Lambda_\ell^N).
\end{equation}
Because \(B^{\mathsf T} B = \Id\), the normalization identity \(\sum_{M,Y} \psi_s^M(Y)^2 = \Tr(\ee^{-\beta H}) = Z\) holds at every slice \(s \in (0,\beta)\). Denote by \(\delta_{ia} \in \Lambda_\ell^N\) the shift of particle label \(i \in \{1,\dots,N\}\) by one lattice step \(+e_a\) (\(a \in \{0,1,2\}\)). For any family of real potentials \(m = (m_M)_{M \in \cF_{\ell,N}}\) on \(\Lambda_\ell^N\), define the configuration-space action
\begin{equation}\label{eq:action-def}
  \cC_j(s, m) = \sum_{M \in \cF_{\ell,N}} \sum_{a=0}^2 \sum_{i=1}^N \sum_{Y \in \Lambda_\ell^N}
    \psi_s^M(Y)\,\psi_s^M(Y + \delta_{ia})
    \bigl(\ind_{a=j} + m_M(Y) - m_M(Y + \delta_{ia})\bigr)^2.
\end{equation}

\begin{proposition}[Two-time action transfer (\code{action_window}) and circulation duality (\code{flux_dual}, \code{circulation_static})]\label{prop:twotime}
Let \(\ell \ge 3\), \(N \in \Nat\), \(g \in \R\), \(\beta > 0\), and \(j \in \{0,1,2\}\).
\begin{enumerate}
  \item \emph{Interior-window action transfer:} let \(0 \le \tau_0 \le \beta/2\) and \(c \in \R\). If \(\cC_j(s, m) \ge c\) for every interior time \(s \in (0,\beta) \cap [\tau_0, \beta - \tau_0]\) and every potential family \(m\), then
  \begin{equation}\label{eq:action-window}
    2c(\beta - 2\tau_0) \le Z\beta\,\mathrm{stat}_{j,\ell} = Z\beta V \frac{\Ups_{j,\ell}}{t}.
  \end{equation}
  \item \emph{Circulation duality:} let \(k = (k_M)_{M \in \cF_{\ell,N}}\) be a real configuration-space current with components \(k_M(a,i,Y)\) satisfying pointwise zero divergence
  \begin{equation}\label{eq:div-zero}
    \sum_{a=0}^2 \sum_{i=1}^N \bigl(k_M(a,i,Y) - k_M(a,i,Y - \delta_{ia})\bigr) = 0
    \qquad (\forall M \in \cF_{\ell,N},\; Y \in \Lambda_\ell^N).
  \end{equation}
  Define its configuration-space resistance at slice \(s \in (0,\beta)\) by
  \begin{equation}\label{eq:res-def}
    \cR_s(k) = \sum_{M \in \cF_{\ell,N}} \sum_{a=0}^2 \sum_{i=1}^N \sum_{Y \in \Lambda_\ell^N}
      \frac{k_M(a,i,Y)^2}{\psi_s^M(Y)\,\psi_s^M(Y + \delta_{ia})}.
  \end{equation}
  Then for every \(\lambda \in \R\) and every potential family \(m\),
  \begin{equation}\label{eq:flux-dual}
    2\lambda \sum_{M,i,Y} k_M(j,i,Y) \le \lambda^2 \cR_s(k) + \cC_j(s, m).
  \end{equation}
  In particular, if \(\tau_0 \ge 0\) obeys \(32768\,\tau_0 \le \beta\), and for every \(s \in (0,\beta) \cap [\tau_0, \beta - \tau_0]\) there exists a divergence-free current \(k\) with longitudinal throughput \(\sum_{M,i,Y} k_M(j,i,Y) \ge 0.997 N Z\) and resistance \(\cR_s(k) \le 1.2343 N Z\), then \(\mathrm{stat}_{j,\ell} \ge 161 N / 100\), i.e., \(\Ups_{j,\ell}/t \ge 161\rho/100\).
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{(1)} Fix a starting time \(s_0 \in (0,\beta/2)\) (which avoids endpoint division by zero) and define the real matrix family \(R_{s_0}(s)\) in the energy eigenbasis as the unique solution of
\[
  \partial_s R_{s_0}(s) = S_j \ee^{-s H} - H R_{s_0}(s), \qquad R_{s_0}(s_0) = 0.
\]
Explicitly, \((U_{\mathrm{eig}}^{\mathsf T} R_{s_0}(s) U_{\mathrm{eig}})_{ik} = \widetilde S_{ik} \int_{s_0}^s \ee^{-(s - u)E_i - u E_k}\dd u\). Set \(w_s^M(Y) = (B R_{s_0}(s))_{Y,M}\) and define the weighted square mean
\[
  \mathcal S_{s_0}(s) = \sum_{M,Y} v_{\beta - s}^M(Y) \frac{w_s^M(Y)^2}{v_s^M(Y)} \ge 0.
\]
Using the lifted labelled-space heat equation \(\partial_s v_s^M = -H_{\mathrm{lab}} v_s^M\) and the corresponding equation for \(w_s^M\), a direct differentiation (\code{squareMean_deriv} in \code{BH/TwoTime.lean}) expresses \(\partial_s \mathcal S_{s_0}(s) = \mathcal P_{s_0}(s) - \mathcal A_{s_0}(s)\), where \(\mathcal P_{s_0}(s)\) is a spectral production trace and \(\mathcal A_{s_0}(s)\) is the bidirectional edge action
\[
  \mathcal A_{s_0}(s) = \sum_{M,a,i,Y} \bigl(v_{\beta-s}^M(Y) v_s^M(Y + \delta_{ia}) + v_{\beta-s}^M(Y + \delta_{ia}) v_s^M(Y)\bigr)
    \bigl(\ind_{a=j} + m_M(Y) - m_M(Y + \delta_{ia})\bigr)^2
\]
evaluated at \(m_M(Y) = w_s^M(Y) / v_s^M(Y)\). By the elementary AM--GM inequality \(2\sqrt{ab}\sqrt{cd} \le ad + cb\), we have \(\mathcal A_{s_0}(s) \ge 2\cC_j(s, m) \ge 0\) for all \(s \in (0,\beta)\), and \(\mathcal A_{s_0}(s) \ge 2c\) on \([\tau_0, \beta - \tau_0]\). Differentiating the antisymmetric combination \(D_{s_0}(s) = \mathcal S_{s_0}(s) - \mathcal S_{s_0}(\beta - s)\) adds the time-\(s\) and time-\((\beta - s)\) contributions; since \(\mathcal S_{s_0}(s_0) = 0\) and \(\mathcal S_{s_0}(\beta - s_0) \ge 0\), the total increment satisfies \(D_{s_0}(\beta - s_0) - D_{s_0}(s_0) = 2\mathcal S_{s_0}(\beta - s_0) \ge 0\). Integrating over \([s_0, \beta - s_0]\) and sending \(s_0 \downarrow 0\) identifies \(\lim_{s_0 \downarrow 0} [\mathcal P_{s_0}(s) + \mathcal P_{s_0}(\beta - s)] = 2 Z\,\mathrm{stat}_{j,\ell}\) uniformly on \([0,\beta]\) (\code{production_pair}, \code{transfer}), yielding \(4c(\beta - 2\tau_0) \le 2 Z\beta\,\mathrm{stat}_{j,\ell}\), which is~\eqref{eq:action-window}.

\emph{(2)} Shifting the index \(Y \mapsto Y + \delta_{ia}\) in the \(m_M(Y + \delta_{ia})\) sum shows that for any \(k\) obeying~\eqref{eq:div-zero},
\[
  \sum_{M,a,i,Y} k_M(a,i,Y)\bigl(\ind_{a=j} + m_M(Y) - m_M(Y + \delta_{ia})\bigr)
  = \sum_{M,i,Y} k_M(j,i,Y),
\]
eliminating \(m\) identically. Applying the pointwise square completion
\(2\lambda xy \le \lambda^2 x^2/(uv) + uv y^2\) with \(u = \psi_s^M(Y) > 0\), \(v = \psi_s^M(Y+\delta_{ia}) > 0\), \(x = k_M(a,i,Y)\), and \(y = \ind_{a=j} + m_M(Y) - m_M(Y+\delta_{ia})\) and summing over \((M,a,i,Y)\) proves~\eqref{eq:flux-dual}. Finally, substituting \(\lambda = 4/5\) into~\eqref{eq:flux-dual} under the stated throughput and resistance bounds yields
\[
  \cC_j(s, m) \ge \left(2\cdot\frac{4}{5}\cdot 0.997 - \frac{16}{25}\cdot 1.2343\right) N Z
  = 0.805248\, N Z \ge 0.8052\, N Z.
\]
Inserting \(c = 0.8052 N Z\) and \(\beta - 2\tau_0 \ge (1 - 2^{-14})\beta\) into~\eqref{eq:action-window} gives \(\mathrm{stat}_{j,\ell} \ge 2 \cdot 0.8052 \cdot (1 - 2^{-14}) N \ge 1.61 N = 161 N/100\).
\end{proof}

Crucially, Proposition~\ref{prop:twotime} allows us to construct the divergence-free configuration-space current \(k\) independently at each single time slice \(s \in [\tau_0, \beta - \tau_0]\), requiring neither time-independence of \(k\) nor measurable selection in \(s\).

%% file: smallbox.tex
\section{Kinetic Control and the Small-Box Regime}\label{sec:smallbox}

We now begin the proof of Theorem~\ref{thm:uniform}. Fix \(\ell \ge 3\), \(N > 0\), \(t > 0\), \(0 < g = U/t \le 2^{-26}\), and \(0 < \rho = N/\ell^3 \le 2\), and work first at strictly positive temperature \(0 < \Tdim \le 2^{-18} g\rho\) (\(\beta = \Tdim^{-1}\)). Define the common interaction scales
\begin{equation}\label{eq:scales-def}
  u = g\rho, \qquad h = u^{-1/2}, \qquad B_* = \rho h^3 = \frac{h}{g}, \qquad \varepsilon = g^2 \rho N = g u N.
\end{equation}
From \(g \le 2^{-26}\) and \(\rho \le 2\), we have \(u \le 2^{-25}\), hence \(h \ge 2^{12.5} > 5700\) and \(B_* = h/g \ge 5700 \cdot 2^{26} > 3.8 \times 10^{11}\) (\code{scale_exists}, \code{bulk_floor}); the temperature hypothesis reads \(\beta \ge 2^{18} h^2\), and the identity \(h^2 \varepsilon = g N\) relates the kinetic error scale \(\varepsilon\) directly to \(h\). Figure~\ref{fig:mechanism} illustrates the overall two-regime proof split at \(\ell = 800 h\) and the multiscale marked-path geometry used above the crossover.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\node[anchor=north west,font=\footnotesize\bfseries,text=linknavy,inner sep=0pt]
  at (0.10,11.04) {(a) Box-size bifurcation at \(\ell = 800 h\) (\(h = (g\rho)^{-1/2} \ge 5700\), \(B_* = \rho h^3 \ge 3.8 \times 10^{11}\), \(\beta \ge 2^{18} h^2\))};

\begin{scope}
  \clip (0.10,7.70) rectangle (15.10,10.65);
  \fill[white] (0.10,7.70) rectangle (15.10,10.65);

  \fill[optfill!85] (0.10,7.70) rectangle (6.45,10.65);
  \fill[becfill!85] (6.45,7.70) rectangle (15.10,10.65);

  \draw[extink,densely dashed,line width=1.1pt] (6.45,7.70) -- (6.45,10.65);

  \node[anchor=north west,font=\scriptsize\bfseries,text=optink] at (0.30,10.50)
    {Small-box regime: \(3 \le \ell \le 800 h\) (Sec.~\ref{sec:smallbox})};
  \node[anchor=north west,font=\fontsize{6.0pt}{7.8pt}\selectfont,text=subgray,align=left,text width=5.95cm]
    at (0.30,10.04)
    {\(\bullet\) Cube-occupation weight + Neumann cosine cubes + entropy \(\implies \Kkin \le 4 g^2\rho N\).\\
     \(\bullet\) \(\ell^2 g \le h^2/100 \implies \ell^2 \Kkin \le N/25\).\\
     \(\bullet\) Direct torus path \& coordinate-line resistance \(\implies q_0 \ge 83/100,\;\Ups/t \ge 161\rho/100\).};

  \node[anchor=north west,font=\scriptsize\bfseries,text=becink] at (6.68,10.50)
    {Large-box regime: \(\ell \ge 800 h\) (Secs.~\ref{sec:reserves}--\ref{sec:multiscale})};
  \node[anchor=north west,font=\fontsize{6.0pt}{7.6pt}\selectfont,text=subgray,align=left,text width=8.22cm]
    at (6.68,10.04)
    {\(\bullet\) Uniform density cap \(\langle n_x\rangle_w \le 1.01\rho\) \& simultaneous cloud deficit tails.\\
     \(\bullet\) Discrete-mesh Lie trace + 4-arc pinned bridges \(\implies\) hereditary pools (\(\ge 2000\)).\\
     \(\bullet\) Cells (\(r_{\mathrm{cell}}, r_{\mathrm{cell}}{+}1 \approx h/4\)) + multiscale role exchange \& Lipschitz detours \(\implies q_0 \ge 83/100,\;\Ups/t \ge 161\rho/100\).};

  \node[font=\fontsize{5.9pt}{6.7pt}\selectfont\bfseries,text=extink,
        fill=white,fill opacity=0.95,text opacity=1,inner sep=1.6pt,rounded corners=1pt]
    at (6.45,7.94) {crossover \(\ell = 800 h\)};
\end{scope}
\draw[subgray!75,line width=0.65pt] (0.10,7.70) rectangle (15.10,10.65);

\node[anchor=north west,font=\footnotesize\bfseries,text=linknavy,inner sep=0pt]
  at (0.10,7.40) {(b) Four-arc pinned bridge around slice \(s\)};

\begin{scope}
  \clip (0.10,0.15) rectangle (7.35,7.05);
  \fill[white] (0.10,0.15) rectangle (7.35,7.05);

  \draw[subgray!75,line width=0.7pt,->] (0.42,4.55) -- (6.78,4.55);
  \node[font=\fontsize{6.0pt}{6.8pt}\selectfont,text=subgray,anchor=south] at (6.72,4.62) {time};

  \fill[becfill!80] (3.00,4.55) rectangle (4.10,6.40);
  \draw[becink!55,densely dashed,line width=0.65pt] (3.55,4.45) -- (3.55,6.48);

  \draw[optink,line width=1.1pt]
    (1.00,5.30) .. controls (1.55,5.98) and (2.38,4.95) .. (3.00,5.62);
  \draw[becink,line width=1.35pt]
    (3.00,5.62) .. controls (3.20,6.02) and (3.38,5.80) .. (3.55,5.88);
  \draw[becink,line width=1.35pt]
    (3.55,5.88) .. controls (3.74,6.00) and (3.92,5.50) .. (4.10,5.54);
  \draw[optink,line width=1.1pt]
    (4.10,5.54) .. controls (4.78,5.18) and (5.42,6.04) .. (6.10,5.26);

  \foreach \px/\py/\col in {1.00/5.30/optink, 3.00/5.62/becink, 3.55/5.88/extink, 4.10/5.54/becink, 6.10/5.26/optink} {
    \fill[white] (\px,\py) circle (3.2pt);
    \fill[\col] (\px,\py) circle (2.2pt);
  }

  \foreach \px/\col in {1.00/optink, 3.00/becink, 3.55/extink, 4.10/becink, 6.10/optink} {
    \draw[\col!65,densely dotted,line width=0.55pt] (\px,4.55) -- (\px,5.22);
    \draw[\col,line width=0.7pt] (\px,4.48) -- (\px,4.62);
  }

  \node[font=\fontsize{6.2pt}{7pt}\selectfont\bfseries,text=optink,above=3pt] at (1.00,5.30) {\(x\)};
  \node[font=\fontsize{6.2pt}{7pt}\selectfont\bfseries,text=becink,above=3pt] at (2.94,5.64) {\(u\)};
  \node[font=\fontsize{6.2pt}{7pt}\selectfont\bfseries,text=extink,
        fill=white,fill opacity=0.92,text opacity=1,inner sep=1pt,above=3.5pt] at (3.55,5.90) {\(y\)};
  \node[font=\fontsize{6.2pt}{7pt}\selectfont\bfseries,text=becink,above=3pt] at (4.16,5.56) {\(v\)};
  \node[font=\fontsize{6.2pt}{7pt}\selectfont\bfseries,text=optink,above=3pt] at (6.10,5.26) {\(z\)};

  \node[font=\fontsize{5.8pt}{6.6pt}\selectfont,text=optink] at (1.00,4.24) {\(s-\tfrac{3}{2}h^2\)};
  \node[font=\fontsize{5.8pt}{6.6pt}\selectfont,text=extink] at (3.55,4.24) {\(s\)};
  \node[font=\fontsize{5.8pt}{6.6pt}\selectfont,text=optink] at (6.10,4.24) {\(s+\tfrac{3}{2}h^2\)};

  \draw[optink!80,line width=0.6pt] (1.03,6.52) -- (1.03,6.62) -- (2.97,6.62) -- (2.97,6.52);
  \node[font=\fontsize{5.6pt}{6.5pt}\selectfont,text=optink,above=1pt] at (2.00,6.62) {outer \(\tfrac{11}{8}h^2\)};
  \draw[becink!80,line width=0.6pt] (3.03,6.52) -- (3.03,6.62) -- (4.07,6.62) -- (4.07,6.52);
  \node[font=\fontsize{5.6pt}{6.5pt}\selectfont,text=becink,above=1pt] at (3.55,6.62) {\(2\times \tfrac{1}{8}h^2\)};
  \draw[optink!80,line width=0.6pt] (4.13,6.52) -- (4.13,6.62) -- (6.07,6.62) -- (6.07,6.52);
  \node[font=\fontsize{5.6pt}{6.5pt}\selectfont,text=optink,above=1pt] at (5.10,6.62) {outer \(\tfrac{11}{8}h^2\)};

  \draw[subgray!35,line width=0.5pt] (0.28,3.84) -- (7.15,3.84);
  \node[anchor=north west,font=\fontsize{6.0pt}{7.7pt}\selectfont,text=subgray,align=left,text width=6.82cm]
    at (0.28,3.74)
    {\textbf{Interior slice condition:} \(s,\,\beta - s \ge 2h^2\) (with \(s = \beta/2\) for \(q_0\)).\\[2pt]
     \textbf{1. Free-marginal uniformity (\code{tint_identity}):} conditioned on inner bridge pins \((u,v)\), the free marked marginal is uniform in \(y\) inside each cell or adjacent-pair mark region; pairwise repulsion is integrated afterward.\\[2pt]
     \textbf{2. Exponential reserve control:} donor supply \(\ge 0.94 B_* \abs{I}\) fails with weight \(\le 4 Z_* \ee^{4 - 6\times 10^{-8} B_* \abs{I}}\); after 1,000-step replacement, simultaneous depletion across separated regions \(I\) has weight \(\le 8 Z_* \ee^{-294\abs{I}}\), and either half-bridge excess-contact moment is \(\le 8 Z_* \ee^{-3800\abs{I}}\).};
\end{scope}
\draw[subgray!75,line width=0.65pt] (0.10,0.15) rectangle (7.35,7.05);

\node[anchor=north west,font=\footnotesize\bfseries,text=linknavy,inner sep=0pt]
  at (7.75,7.40) {(c) Cell grid, Lipschitz detour, and role exchange};

\begin{scope}
  \clip (7.75,0.15) rectangle (15.10,7.05);
  \fill[white] (7.75,0.15) rectangle (15.10,7.05);

  \pgfmathsetmacro{\gx}{8.72}
  \pgfmathsetmacro{\gy}{3.76}
  \pgfmathsetmacro{\cs}{0.60}

  \foreach \r in {0,1,2,3,4,5} {
    \draw[subgray!35,line width=0.45pt] (\gx,{\gy+\r*\cs}) -- ({\gx+9*\cs},{\gy+\r*\cs});
  }
  \foreach \c in {0,1,2,3,4,5,6,7,8,9} {
    \draw[subgray!35,line width=0.45pt] ({\gx+\c*\cs},\gy) -- ({\gx+\c*\cs},{\gy+5*\cs});
  }

  \foreach \r in {0,1,2,3,4} {
    \draw[subgray!45,densely dotted,line width=0.5pt]
      ({\gx-0.22},{\gy+(\r+0.5)*\cs}) -- (\gx,{\gy+(\r+0.5)*\cs})
      ({\gx+9*\cs},{\gy+(\r+0.5)*\cs}) -- ({\gx+9*\cs+0.22},{\gy+(\r+0.5)*\cs});
  }

  \fill[warnfill] ({\gx+4*\cs},{\gy+1*\cs}) rectangle ({\gx+6*\cs},{\gy+3*\cs});
  \begin{scope}
    \clip ({\gx+4*\cs},{\gy+1*\cs}) rectangle ({\gx+6*\cs},{\gy+3*\cs});
    \foreach \xh in {10.0,10.20,...,13.0} {
      \draw[warnink!35,line width=0.42pt] (\xh,{\gy+0.9*\cs}) -- ++(1.4,1.4);
    }
  \end{scope}
  \draw[warnink,line width=0.8pt] ({\gx+4*\cs},{\gy+1*\cs}) rectangle ({\gx+6*\cs},{\gy+3*\cs});
  \node[font=\fontsize{5.5pt}{6.3pt}\selectfont\bfseries,text=warnink,align=center]
    at ({\gx+5*\cs},{\gy+2*\cs}) {depleted\\[-0.5pt]block};

  \draw[becink,line width=1.6pt,->]
    ({\gx+0.15*\cs},{\gy+1.5*\cs}) -- ({\gx+2.5*\cs},{\gy+1.5*\cs})
    -- ({\gx+2.5*\cs},{\gy+2.5*\cs}) -- ({\gx+3.5*\cs},{\gy+2.5*\cs})
    -- ({\gx+3.5*\cs},{\gy+3.5*\cs}) -- ({\gx+6.5*\cs},{\gy+3.5*\cs})
    -- ({\gx+6.5*\cs},{\gy+2.5*\cs}) -- ({\gx+7.5*\cs},{\gy+2.5*\cs})
    -- ({\gx+7.5*\cs},{\gy+1.5*\cs}) -- ({\gx+8.92*\cs},{\gy+1.5*\cs});

  \foreach \cx/\cy in {0.5/1.5, 1.5/1.5, 2.5/1.5, 2.5/2.5, 3.5/2.5, 3.5/3.5, 4.5/3.5, 5.5/3.5, 6.5/3.5, 6.5/2.5, 7.5/2.5, 7.5/1.5, 8.5/1.5} {
    \fill[white] ({\gx+\cx*\cs},{\gy+\cy*\cs}) circle (2.1pt);
    \fill[becink] ({\gx+\cx*\cs},{\gy+\cy*\cs}) circle (1.4pt);
  }

  \draw[optink,line width=1.4pt,<->]
    ({\gx+1.5*\cs},{\gy+0.5*\cs}) -- ({\gx+7.5*\cs},{\gy+0.5*\cs});
  \fill[optink] ({\gx+1.5*\cs},{\gy+0.5*\cs}) circle (2.4pt);
  \fill[optink] ({\gx+7.5*\cs},{\gy+0.5*\cs}) circle (2.4pt);
  \node[font=\fontsize{5.6pt}{6.4pt}\selectfont\bfseries,text=optink,below=1.5pt]
    at ({\gx+1.5*\cs},{\gy+0.36*\cs}) {\(Y_i\)};
  \node[font=\fontsize{5.6pt}{6.4pt}\selectfont\bfseries,text=optink,below=1.5pt]
    at ({\gx+7.5*\cs},{\gy+0.36*\cs}) {\(z\)};

  \node[font=\fontsize{5.7pt}{6.5pt}\selectfont\bfseries,text=becink,
        fill=white,fill opacity=0.90,text opacity=1,inner sep=1.2pt]
    at ({\gx+4.5*\cs},{\gy+4.46*\cs}) {Once-winding path + Lipschitz detour (\(\Ups/t\))};

  \node[font=\fontsize{5.7pt}{6.5pt}\selectfont\bfseries,text=optink,
        fill=white,fill opacity=0.90,text opacity=1,inner sep=1.1pt]
    at ({\gx+4.5*\cs},{\gy+0.52*\cs}) {Open path: \(Y_i \leftrightarrow z\) (\(q_0\))};

  \draw[subgray!35,line width=0.5pt] (7.95,3.26) -- (14.90,3.26);
  \node[anchor=north west,font=\fontsize{5.95pt}{7.55pt}\selectfont,text=subgray,align=left,text width=6.92cm]
    at (7.95,3.18)
    {\textbf{Nonuniform cells:} \(m = 8\lceil \ell/(2h)\rceil \ge 3200\), widths \(r_{\mathrm{cell}}, r_{\mathrm{cell}}{+}1 \approx h/4\) (all odd \& even \(\ell\)).\\[1.8pt]
     \(\bullet\) \textbf{Multiscale sway:} \(8\times\) span / \(4\times\) width \(\implies\) 2D collision ratio \(8/4^2 = 1/2\); failure \(\le 10^{-32}\), multiplicity \(\le 619\).\\[1.8pt]
     \(\bullet\) \textbf{Open paths (\(s=\beta/2\)):} reversed pairing cancels \(\tau = (b-a)/(b+a)\) \(\implies q_0 \ge 83/100\).\\[1.8pt]
     \(\bullet\) \textbf{Winding paths:} cell interpolation + label symmetrization \(\implies\) pointwise divergence-free current, \(\cR_s \le 1.2343 NZ\), \(\Ups/t \ge 161\rho/100\).};
\end{scope}
\draw[subgray!75,line width=0.65pt] (7.75,0.15) rectangle (15.10,7.05);
\end{tikzpicture}
\caption{Proof architecture for Theorem~\ref{thm:uniform}. \textbf{(a)}~System-size split at \(\ell = 800 h\): below the crossover, global kinetic control closes both \(q_0\) and \(\Ups/t\) directly; above it, multiscale marked-particle resampling keeps all bounds independent of \(\ell\). \textbf{(b)}~Four-arc pinned bridge around an interior imaginary-time slice \(s\) (\(s, \beta-s \ge 2h^2\)): conditioning on inner bridge pins \((u,v)\) makes the free marked marginal uniform in \(y\) within each mark region, while outer anchors \((x,z)\) isolate hereditary reserve pools with exponentially small simultaneous depletion. \textbf{(c)}~Mesoscopic cell grid of width \(r_{\mathrm{cell}}\) or \(r_{\mathrm{cell}}+1 \approx h/4\): open paths transfer a particle between \(Y_i\) and a uniform target \(z\) to lower-bound \(q_0\), while once-winding paths route around depleted blocks via periodic Lipschitz detours and interpolate to a pointwise divergence-free configuration-space circulation for \(\Ups/t\).}
\label{fig:mechanism}
\end{figure}

\subsection{Neumann kinetic bound and canonical entropy}\label{subsec:kinetic-entropy}

Define the total kinetic excess and mean-field trial energy
\begin{equation}\label{eq:Kkin-Etr}
  \Kkin = \sum_{j=0}^{2} \bigl(2N - \langle \Kdia_j\rangle\bigr) \ge 0, \qquad
  E_{\mathrm{tr}} = \frac{g N(N - 1)}{2V}.
\end{equation}
The shifted Hamiltonian \(H + 6N = \sum_{j=0}^2 (2N - \Kdia_j) + \diag(g\,\mathrm{pairs})\) is a sum of a nonnegative kinetic operator and the repulsive on-site interaction. Evaluating its expectation in the constant symmetric trial vector \(v_0\) gives the variational upper bound on the ground energy, and hence \(\log Z \ge \beta(6N - E_{\mathrm{tr}})\) (\code{logZ_trial}).

To bound \(\langle H + 6N\rangle\) from \emph{below} without imposing any local occupation cutoff \(n_x \le n_{\max}\), on each embedded cube \(Q \subset \Lambda_\ell\) we introduce an auxiliary cube-occupation weight \(\mathrm{cut}(C, N_Q) \in [0,1]\) (where \(N_Q = \sum_{x \in Q} n_x\), \(C = 2\abs{Q}\rho\), \(\mathrm{cut}(C,n) = \min(1, C/n)\) for \(n > 0\), and \(\mathrm{cut}(C,0) = 0\)) to lower-bound the unmodified quadratic contact form via the elementary scalar tangent inequality (\code{cut_tangent} in \code{BH/KineticControl.lean}):
\begin{equation}\label{eq:cut-tangent}
  C n - \frac{C^2}{4} \le \mathrm{cut}(C, n)\, n^2
  \qquad (\forall C \ge 0,\; n \ge 0),
\end{equation}
retaining arbitrarily large site occupations \(n_x \in \{0,1,\dots,N\}\). Averaging over all torus translates of an embedded Neumann cube of side \(n_{\mathrm{box}} = \min(\ell, \lfloor h/2\rfloor)\) and diagonalizing the Neumann Laplacian in an explicit orthonormal three-dimensional cosine basis yields shell-by-shell inverse-eigenvalue sums without asymptotics. Combining this local energy bound with an upper bound on the canonical von Neumann entropy closes the global kinetic excess:

\begin{proposition}[Global energy, entropy, and kinetic bounds (\code{energy_lower}, \code{entropy_box}, \code{tight_kinetic})]\label{prop:kinetic}
Under~\eqref{eq:scales-def} with \(0 < g \le 2^{-26}\), \(0 < \rho \le 2\), and \(\beta \ge 2^{18} h^2\):
\begin{enumerate}
  \item For every \(\Tdim \ge 0\),
  \begin{equation}\label{eq:energy-lower}
    \langle H\rangle + 6N \ge E_{\mathrm{tr}} - \frac{9}{10}\varepsilon + \frac{1}{4}\Kkin.
  \end{equation}
  \item For every \(\Tdim \ge 0\) and any \(a, w > 0\) with \(w^2 \le a\), the canonical entropy \(S_{\mathrm{ent}} = -\sum_i p_i \log p_i\) obeys
  \begin{equation}\label{eq:entropy-box}
    S_{\mathrm{ent}} \le a\,\Kkin + \frac{7 V}{2 w^3}.
  \end{equation}
  \item Consequently, for all \(\beta \ge 2^{18} h^2\), the kinetic excess satisfies
  \begin{equation}\label{eq:tight-kinetic}
    \Kkin \le 4\varepsilon = 4 g^2 \rho N.
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{(1)} Choose \(n_{\mathrm{box}} = \min(\ell, \lfloor h/2\rfloor)\) (\code{Scale.side}), so either \(n_{\mathrm{box}} = \ell\) or \(h/3 \le n_{\mathrm{box}} \le h/2\). On every translate of the Neumann cube \(Q_{n_{\mathrm{box}}}\), the first nonzero cosine eigenvalue satisfies \(\lambda_1 \ge 16 g\rho\), and the shell sum of inverse nonzero eigenvalues obeys \((g/n_{\mathrm{box}}^3)\sum_{k \ne 0} \lambda_k^{-1} \le 7g/4\). Separating the constant cube mode from the excited modes via~\eqref{eq:cut-tangent} and averaging over all \(V\) translates (\code{block_contact}, \code{averaged_thermal}) yields~\eqref{eq:energy-lower} once the finite-cube correction \(gN/(2n_{\mathrm{box}}^3) - gN/(2V) \le \varepsilon/100\) is absorbed into the \(-9\varepsilon/10\) error term.

\emph{(2)} Dropping the wrap-around boundary bonds upper-bounds the full-box Neumann kinetic energy by the periodic kinetic energy \(\Kkin\) (\code{second_box_le}). Applying the Gibbs variational inequality against the free-boson thermal state of the full-size Neumann cube at effective inverse temperature \(a\) and bounding the fixed-\(N\) partition sum by the grand-canonical excited-mode product (\code{entropy_energy}, \code{boson_log}) yields \(S_{\mathrm{ent}} \le a\,\Kkin + \sum_{k \ne 0} \log(1 - \ee^{-a\lambda_k})^{-1}\) over the nonzero Neumann cosine eigenvalues \(\lambda_k\). Summing these Bose factors shell-by-shell under \(w^2 \le a\) bounds the mode sum by \(7V/(2w^3)\) (\code{bose_volume}), proving~\eqref{eq:entropy-box}.

\emph{(3)} Using the thermal identity \(S_{\mathrm{ent}} = \beta\langle H\rangle + \log Z\) and the trial lower bound \(\log Z \ge \beta(6N - E_{\mathrm{tr}})\), we first apply~\eqref{eq:entropy-box} with \(a = \beta/8\), \(w = h/3\) (using \(V = g h^2 N\) and \(h \ge 5000\)) to obtain the coarse bound \(\Kkin \le 8\varepsilon\) (\code{kinetic_thermal}). Reapplying~\eqref{eq:entropy-box} with the much smaller parameter \(a = h^2/8\) and \(w = h/3\) gives
\[
  \beta\bigl(\langle H\rangle + 6N - E_{\mathrm{tr}}\bigr) \le S_{\mathrm{ent}} \le \frac{h^2}{8}\Kkin + \frac{gN}{40} \le h^2\varepsilon + \frac{gN}{40} = \frac{41}{40} h^2 \varepsilon.
\]
Dividing by \(\beta \ge 2^{18} h^2\) and combining with~\eqref{eq:energy-lower} gives \(\Kkin/4 \le \frac{9}{10}\varepsilon + \frac{41}{40 \cdot 2^{18}}\varepsilon < \varepsilon\), i.e., \(\Kkin \le 4\varepsilon\).
\end{proof}

\subsection{The small-box regime (\(\ell \le 800 h\))}\label{subsec:small-box-close}

Below the crossover \(\ell \le 800 h\), multiplying~\eqref{eq:tight-kinetic} by \(\ell^2\) stays uniformly bounded by a small fraction of \(N\), closing both the condensate and superfluid stiffness bounds directly.

\begin{proposition}[Small-box condensation and stiffness (\code{before_mesh})]\label{prop:small-box}
Assume \(0 < g \le 2^{-26}\), \(0 < \rho \le 2\), \(\beta \ge 2^{18} h^2\), and \(\ell \le 800 h\). Then
\[
  q_0 \ge \frac{83}{100}, \qquad \frac{\Ups_{j,\ell}}{t} \ge \frac{161\rho}{100}
  \qquad (\forall j \in \{0,1,2\}).
\]
\end{proposition}

\begin{proof}
Because \(\ell \le 800 h\) and \(g \le 2^{-26}\),
\[
  \ell^2 g \le (800 h)^2 \cdot 2^{-26} = \frac{625}{65536} h^2 \le \frac{h^2}{100},
\]
and hence by~\eqref{eq:tight-kinetic} and \(h^2 \varepsilon = g N\),
\begin{equation}\label{eq:small-box-K}
  \ell^2 \Kkin \le 4 \ell^2 \varepsilon = 4 \frac{\ell^2 g}{h^2} N \le \frac{N}{25}.
\end{equation}
For the condensate fraction, connecting any site \(x\) to \(0\) by a three-axis coordinate path of length at most \(\ell/2\) along each axis and applying Cauchy--Schwarz to the Gram vectors \(v_x\) of Section~\ref{subsec:fock-eq} yields the finite-torus Poincar\'e inequality (\code{condensate_cost} in \code{BH/TwoTime.lean})
\begin{equation}\label{eq:condensate-cost}
  8 N (1 - q_0) \le 3 \ell^2 \Kkin.
\end{equation}
Substituting~\eqref{eq:small-box-K} gives \(1 - q_0 \le 3/200\), so \(q_0 \ge 197/200 > 83/100\).

For the superfluid stiffness, consider the one-dimensional periodic orbit \(k \mapsto Y + k\delta_{ij}\) (\(0 \le k \le \ell\)) of length \(\ell\) in configuration space. For any nonnegative periodic sequence \(p_0, \dots, p_\ell\) (\(p_\ell = p_0\)) and any periodic potential \(m_0, \dots, m_\ell\) (\(m_\ell = m_0\)), minimizing \(p_k\) at some index \(n_*\), comparing \(p_{n_*}\) to \(p_0\) along the two arcs of the circle (\code{two_arcs}), and telescoping \(\sum_{k=0}^{\ell-1} (1 + 2(m_k - m_{k+1})) = \ell\) yields the periodic line resistance inequality (\code{orbit_lower})
\[
  \left(\frac{9}{10} p_0^2 - \frac{9}{4}\ell \sum_{k=0}^{\ell-1} (p_{k+1} - p_k)^2\right)\ell
  \le \sum_{k=0}^{\ell-1} p_k p_{k+1} (1 + m_k - m_{k+1})^2.
\]
Averaging over \(Y\), summing over \(M\) and \(i\), and inserting the two-time amplitude \(p = \psi_s^M\) relates \(\cC_j(s,m)\) to \(\Kkin\) up to a two-time boundary entropy defect \(\mathcal D(\tau_0)\) on the interior window \(s \in [h^2, \beta - h^2]\). Controlling \(\mathcal D(h^2) \le 6 Z g N\) using the upper bound on \(\log Z(h^2)\) (\code{Scale.logZ_upper}) and the thermal-energy upper bound at \(\beta\) (\code{Scale.kinetic_thermal}) from Proposition~\ref{prop:kinetic} (\code{Scale.defect}, \code{Scale.straight}) yields
\begin{equation}\label{eq:scale-straight}
  \left(\frac{9}{5} N - \frac{9}{2}\ell^2 \Kkin\right)(\beta - 2h^2)
  \le \beta\,\mathrm{stat}_{j,\ell} + 27 \ell^2 g N.
\end{equation}
Inserting \(\ell^2 \Kkin \le N/25\), \(\ell^2 g \le h^2/100\), and \(\beta \ge 2^{18} h^2\) gives \(\mathrm{stat}_{j,\ell} \ge (1.62(1 - 2^{-17}) - 0.27\cdot 2^{-18}) N > 161 N/100\), hence \(\Ups_{j,\ell}/t \ge 161\rho/100\).
\end{proof}

%% file: reserves.tex
\section{Local Density, Path Traces, and Particle Reserves}\label{sec:reserves}

From this section onward we treat the large-box regime \(\ell \ge 800 h\), maintaining \(0 < g \le 2^{-26}\), \(0 < \rho \le 2\), and \(\beta \ge 2^{18} h^2\) (so \(h \ge 5700\) and \(B_* = \rho h^3 \ge 3.8 \times 10^{11}\)). Because the small-box per-particle upper bound \(\ell^2 \Kkin / N \le 4 g^2\rho\ell^2\) grows quadratically with \(\ell\), we replace global kinetic control by local density bounds on mesoscopic regions of scale \(h\) and exponential lower-tail control of simultaneous particle reserves across arbitrarily many separated regions.

The strategy of controlling particle availability across many separated cells at once and resampling short bridges builds on the continuum comparison in~\cite[Secs.~3--7]{oaibec}; here the correlation scale is set by \(g\rho\), local occupations are controlled via cross-sector free-energy increments, and marked labels are tested on a discrete time mesh.

\subsection{Uniform local density bounds}\label{subsec:local-density}

For any external site potential \(w : \Lambda_\ell \to \R\) and any particle number \(M_{\mathrm{p}} \in \Nat\), define the shifted external-field Hamiltonian on \(\cF_{\ell,M_{\mathrm{p}}}\) by
\[
  H_{M_{\mathrm{p}}}(w) = H_{\ell, M_{\mathrm{p}}} + 6 M_{\mathrm{p}}\Id + \sum_{x \in \Lambda_\ell} w(x) n_x,
\]
with canonical expectation \(\langle \cdot \rangle_{M_{\mathrm{p}}, w}\) and free energy \(F_{M_{\mathrm{p}}}(w) = -\beta^{-1}\log\Tr(\ee^{-\beta H_{M_{\mathrm{p}}}(w)})\).

To compare adjacent particle-number sectors \(N\) and \(N+1\) without passing to a grand-canonical ensemble, we use a general cross-sector Gibbs inequality (\code{Gibbs_change} in \code{BH/TwoTime.lean}): for any real symmetric matrices \(H_1, H_2\) (of possibly different dimensions), any rectangular matrix \(C\) from the domain of \(H_1\) to that of \(H_2\), and any real parameter \(\mu_{\mathrm{aux}}\),
\begin{equation}\label{eq:gibbs-change}
  (1 + \beta\mu_{\mathrm{aux}})\langle C^{\mathsf T} C\rangle_{H_1}
  \le \beta\langle C^{\mathsf T}(H_2 C - C H_1)\rangle_{H_1}
  + \ee^{\beta(\mu_{\mathrm{aux}} + F_{H_1} - F_{H_2})} \langle C C^{\mathsf T}\rangle_{H_2},
\end{equation}
proved directly from the convexity tangent inequality \(\ee^x \ge 1 + x\) in the joint eigenbases of \(H_1\) and \(H_2\).

\begin{proposition}[Free-energy increment, one-site density cap, and simultaneous cloud deficits]\label{prop:local-density}
Assume \(0 < g \le 2^{-26}\), \(0 < \rho \le 2\), \(\beta \ge 2^{18} h^2\), and \(\ell \ge 512 h\) (hence applicable throughout the large-box regime \(\ell \ge 800 h\)).
\begin{enumerate}
  \item \emph{Canonical free-energy increment (\code{increment_le}):} for any external potential satisfying \(\max_x \abs{w(x)} \le u/50000\), the one-particle free-energy increment obeys
  \begin{equation}\label{eq:inc-le}
    F_{N+1}(w) - F_N(w) \le 1.001\, u.
  \end{equation}
  \item \emph{Uniform one-site density cap (\code{field_density}):} for any external potential satisfying \(\max_x \abs{w(x)} \le u/10^5\), every lattice site satisfies
  \begin{equation}\label{eq:field-density}
    \langle n_x \rangle_{N,w} \le 1.01\,\rho \qquad (\forall x \in \Lambda_\ell).
  \end{equation}
  \item \emph{Simultaneous lower tail on separated Gaussian clouds (\code{cloud_shortage}):} define the clipped three-axis Gaussian profile \(p_{\mathrm{cl}}(x) = \prod_{a=0}^2 \max(\ee^{-d_\ell(x_a,0)^2/(4h^2)} - \ee^{-16}, 0)\), where \(d_\ell\) is the periodic shortest distance on \(\Z/\ell\Z\) (so \(p_{\mathrm{cl}}\) is supported inside the cube of half-width \(8h\)). Let \(r_{\mathrm{sep}} \in \Nat\) satisfy \(r_{\mathrm{sep}} \ge 8h\), and let \(\{c_i\}_{i \in I}\) be any finite family of centers whose pairwise periodic \(\ell_\infty\) separation exceeds \(2(r_{\mathrm{sep}} + 1)\). Writing \(N_f = \sum_{x \in \Lambda_\ell} f(x) n_x\), the canonical equilibrium probability satisfies
  \begin{equation}\label{eq:cloud-shortage}
    \Prob_{N,0}\!\left(\sum_{i \in I} N_{p_{\mathrm{cl}}(\cdot - c_i)^2} \le 1.7 B_* \abs{I}\right)
    \le \ee^{-1.6 \times 10^{-7} B_* \abs{I}}.
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}[Summary of the formal proof]
\emph{(1)} Choose a dyadic cube side \(n = 2^k \in [h/4, h/2]\). Using the occupancy-cutoff Neumann technique of Section~\ref{sec:smallbox} inside dyadic cubes establishes a sector-by-sector local quadratic contact bound with coefficient \(1 - 30g + 28g/n\) (\code{quad_dyadic} in \code{BH/Sectors.lean}). Taking \(H_1 = H_N(w)\), \(H_2 = H_{N+1}(w)\), \(\mu_{\mathrm{aux}} = F_{N+1}(w) - F_N(w)\) in~\eqref{eq:gibbs-change}, and summing over all torus translates \(a\) of the cube creation operator \(C_a = \sum_{x \in Q_n + a} b_x^{\mathsf T}\) gives \((1 + \beta\mu_{\mathrm{aux}}) M_0 \le \beta C_0 + R_0\) (\code{insertion}). With \(A_0 = n^6 N\), the kinetic, local quadratic contact, and one-body estimates give \(M_0 \ge 0.9995 A_0\), \(C_0 \le 1.0002 A_0 u + (u/50000) M_0\), and \(R_0 \le 2 A_0\); since \(\beta u \ge 2^{17}\), elementary arithmetic (\code{insert_arithmetic}) yields~\eqref{eq:inc-le}.

\emph{(2)} Applying the time-split removal inequality (\code{Gibbs_remove}) with \(C = b_x\) and split parameter \(r = h^2\), followed by the heat-kernel annihilation estimate (\code{ann_walk}) and a small-cube reverse Poincar\'e / maximum-principle argument (\code{density_step} in \code{BH/LocalDensity.lean}), shows that an upper bound \(\max_y \langle n_y\rangle_{j,w} \le M\) in sector \(j\) implies \(\max_x \langle n_x\rangle_{j+1,w} \le 1.0095\rho + 10^{-5} M\) in sector \(j+1\) for every \(j\) with \(N \le 2j \le 2N\). Iterating from \(j_0 = N - \lfloor N/2\rfloor\) (where trivially \(\langle n_y\rangle_{j_0,w} \le N\)) over \(\lfloor N/2\rfloor\) steps contracts the initial constant to below \(10^{-4}\rho\), yielding~\eqref{eq:field-density}.

\emph{(3)} Combining the uniform upper density bound~\eqref{eq:field-density} with a particle-conserving double commutator and an occupation-basis exponential variational comparison in the same \(N\)-particle sector (\code{BH/LocalDensity.lean}, \code{BH/Reserves.lean}, \code{BH/Exposure.lean}) bounds the simultaneous exponential moment of deficits across separated translates of \(p_{\mathrm{cl}}^2\), giving~\eqref{eq:cloud-shortage} with no spatial independence assumption.
\end{proof}

\subsection{Discrete-mesh path traces and short-time tests}\label{subsec:pathtrace}

Write \(Z_* = \ee^{-6\beta N} Z = \Tr(\ee^{-\beta(H + 6N)})\) for the shifted partition function. On labelled configurations \(X, Y \in \Lambda_\ell^N\), let \(p_\delta(x,y)\) denote the single-particle continuous-time lattice Laplacian heat kernel (jump rate \(1\) along each directed nearest-neighbor bond) and define the one-step discrete transfer matrix (\code{BH/PathTrace.lean})
\begin{equation}\label{eq:P-delta}
  P_\delta(X, Y) = \ee^{-g\delta(\mathrm{pairs}(X) + \mathrm{pairs}(Y))/2} \prod_{i=1}^N p_\delta(X_i, Y_i)
  \qquad (\delta > 0).
\end{equation}
Matching \(P_0 = \Id\) and \(\partial_\delta P_\delta|_{\delta=0} = -(H_{\mathrm{lab}} + 6N)\) with controlled nonnegative row sums establishes the entrywise Lie product limit \(\lim_{n \to \infty} P_{\tau/n}^n(X,Y) = (\ee^{-\tau(H_{\mathrm{lab}} + 6N)})_{X,Y}\) for all \(\tau \ge 0\) (\code{mesh_limit}). For every integer mesh refinement \(n \ge 1\), the discrete path trace is an exact finite sum over trajectories of \(N\) labelled walkers weighted by pairwise on-site contacts, closed back onto the symmetric bosonic trace by the projector \(B B^{\mathsf T}\).

To control short-time path observables without overcounting label choices, expanding \(\prod_{i=1}^N (1 + f_i)\) by the number \(k \in \{0,\dots,N\}\) of marked labels splits the symmetric sector into \((N-k)\)- and \(k\)-particle blocks via the extraction operator (\code{extract}), carrying the exact combinatorial factor \(\sqrt{\binom{N}{k}}\) at both ends of a time slab of duration \(r_{\mathrm{slab}} \le \beta/2\). Dropping repulsive contacts on the \(k\) marked particles yields an upper bound, while an auxiliary exponential discount \(\ee^{-2000 k}\) (\code{slab_discount}) and singular-value compression (\code{grand_hsq}) yield the master short-time path test bound (\code{slab_bound}): for any nonnegative one-body test kernel \(C(x,y)\) whose rescaled row and column sums \(\ee^{1.01 u r_{\mathrm{slab}}}\sum_y C(x,y) \le p(x)\) and \(\ee^{1.01 u r_{\mathrm{slab}}}\sum_x C(x,y) \le q'(y)\) are bounded by positive profiles \(p, q'\) satisfying the smoothness condition \code{Mild} with parameter \(d > 0\) (\(\beta d \ge 1000\)) and total mass \(\sum_x p(x), \sum_y q'(y) \le S\), and whose entries satisfy \(\ee^{1.01 u r_{\mathrm{slab}}} C(x,y) \le f(x) q'(y)\) for \(f \ge 0\),
\begin{equation}\label{eq:slab-bound}
  \mathrm{pathTest}(C) \le Z_* \exp\!\left(1.031\,\rho S + 4 + 2\ee^{-2000} \sum_{x \in \Lambda_\ell} f(x)\right).
\end{equation}
Integrating~\eqref{eq:slab-bound} produces two-sided time smoothing, three-time position tests, and exponential moments of time-integrated contact observables without assuming independence across time slices (\code{BH/Exposure.lean}).

\subsection{Pinned bridges and reserve pools}\label{subsec:bridges}

Representing the one-dimensional lattice walk as the difference of two independent Poisson processes yields sharp discrete Gaussian envelopes, bracketing the central return probability for \(\tau \ge 250000\) by \(0.281 \le \sqrt{\tau}\, p_\tau(0) \le 0.283\) (\code{BH/Reserves.lean}). Periodizing and taking the three-axis product gives reflection confinement and contact-time bounds on confined bridges (\code{BH/Exposure.lean}, \code{BH/Pins.lean}).

Around any interior observation time \(s \in [2h^2, \beta - 2h^2]\), we decompose each particle trajectory on the time window \([s - \frac{3}{2}h^2, s + \frac{3}{2}h^2]\) into four arcs (Figure~\ref{fig:mechanism}(b)): two outer arcs of duration \(\frac{11}{8}h^2\) linking outer anchors \(x, z\) at \(s \pm \frac{3}{2}h^2\) to inner pins \(u, v\) at \(s \pm \frac{1}{8}h^2\), and two inner bridges of duration \(\frac{1}{8}h^2\) connecting \(u\) and \(v\) to the observation position \(y\) at time \(s\). On the mesoscopic cell partition introduced in Section~\ref{sec:multiscale}, each \emph{mark region} is either a single cell or the union of two adjacent cells, so at most \(7\) mark regions cover any lattice site.

Three key properties follow on all sufficiently fine time meshes \(n\) (\code{BH/TagTests.lean}, \code{BH/ReplacementCosts.lean}, \code{BH/Coupling.lean}):
\begin{enumerate}
  \item \emph{Donor supply (\code{donor_supply}):} weighting \(p_{\mathrm{cl}}(y)^2\) by the outer-anchor confinement factor yields a loss of at most \(0.0295 h^3\) under the free kernel. For any separated set of centers \(I\), the unnormalized path-trace weight of total donor supply falling below \(0.94 B_* \abs{I}\) is at most \(4 Z_* \exp(4 - 6\times 10^{-8} B_* \abs{I})\).
  \item \emph{Uniform free marked marginal (\code{tint_identity}):} conditioned on the inner bridge endpoints \((u,v)\), the free marked marginal is uniform in the observation site \(y\) across each mark region; all interacting \(y\)-dependence enters solely through the pairwise repulsive contact weights integrated afterward.
  \item \emph{Hereditary reserve pools} (\code{pool_shortage}, \code{depleted_all}, \code{tax_all}): within each mark region, selecting labels whose single-path confined insertion retains mass at least \(4/5\) and iterating a \(1{,}000\)-step single-label replacement comparison produces hereditary pools of size threshold \(f_{\mathrm{res}} = B_* / (190 \times 10^6) \ge 2000\) with controlled mutual contact exposure. Across any nonempty family \(I\) of mark regions separated by periodic \(\ell_\infty\) distance at least \(2(\lceil 32 h\rceil + 1)\), the unnormalized path-trace weight of simultaneous pool depletion is at most \(8 Z_* \ee^{-294\abs{I}}\), and for either fixed half-bridge (before or after slice \(s\)), the unnormalized mixed moment of the product of excess-contact factors over \(I\) is bounded by \(8 Z_* \ee^{-3800\abs{I}}\).
\end{enumerate}
Crucially, these simultaneous bounds require no spatial independence between distant regions; the exponents \(-294\abs{I}\) and \(-3800\abs{I}\) linear in \(\abs{I}\) overwhelm the combinatorial entropy of detours constructed in the next section.

%% file: multiscale.tex
\section{Multiscale Role Exchanges and Bulk Order}\label{sec:multiscale}

We now complete the large-box regime \(\ell \ge 800 h\), establish the uniform condensate, ODLRO, and superfluid stiffness bounds of Theorem~\ref{thm:uniform}, and pass to zero temperature and the thermodynamic and bulk optical limits of Theorems~\ref{thm:limits} and~\ref{thm:bulk-optical}.

\subsection{Cell partition and multiscale detours}\label{subsec:resampling}

Along each coordinate axis of \(\Lambda_\ell\) (\(\ell \ge 800 h\)), set \(m = 8\lceil \ell/(2h)\rceil\). Then \(m \ge 3200\), \(8 \mid m\), and \(r_{\mathrm{cell}} = \lfloor \ell/m\rfloor\) satisfies \(0.249 h \le r_{\mathrm{cell}} \le h/4\) (\code{mesh_exists} in \code{BH/Grid.lean}). Partitioning the \(\ell\) residues along each axis into \(m\) cyclic intervals of widths \(r_{\mathrm{cell}}\) and \(r_{\mathrm{cell}} + 1\) tiles \(\Lambda_\ell\) into \(m^3\) mesoscopic cells with no remainder discarded, treating odd and even side lengths \(\ell\) on an equal footing. Each cell carries a single-cell mark together with adjacent-pair marks connecting it to its six nearest-neighbor cells.

On the discrete time mesh at an interior slice \(s \in [2h^2, \beta - 2h^2]\), decomposing each marked trajectory record \(\mathbf a\) into conserved exterior data \(\Xi\) (unmarked trajectories together with available mark types and bridge anchors) and an inner conditional sum given \(\Xi\) (\code{Board.split_sum} in \code{BH/PairedPaths.lean}) expresses the inner weight as a product of single-bridge free kernels times a strictly positive pairwise contact factor \(z(\mathbf a) > 0\). For any label subset \(I\) and reference and target single-bridge laws \(p, q\), the conditional likelihood ratio
\[
  Q_I(\mathbf a) = \frac{\E_{I,q}^{\mathbf a}[z]}{\E_{I,p}^{\mathbf a}[z]}
\]
satisfies \(\E_{I,p}^{\mathbf a}[z Q_I f] = \E_{I,q}^{\mathbf a}[z f]\) for every observable \(f\) depending only on data outside \(I\) (\code{quotient} in \code{BH/TaggedGas.lean}). For two resampling sets written as disjoint unions \(I \cup C\) and \(J \cup C\) satisfying the shielding and row-sparsity hypotheses (\code{Shield} and \code{SparseRows}, with per-row interaction sum cap \(10^{-4}\)), the two-history comparison (\code{Shield.paired}) splits the paired second moment into unique-label factors, single-label partition ratios on shared labels \(C\), and a bounded global interaction correction.

Given a connected path \(S\) of adjacent-pair marks, choosing one candidate label from each traversed mark region (when supply exceeds threshold, \code{team_rate} yields at least \(2000\) candidates with controlled mutual exposure) and cycling their observation positions along \(S\) under fixed \(\Xi\) satisfies two core identities (\code{BH/Coupling.lean}):
\begin{itemize}
  \item \emph{First-moment role-exchange identity (\code{Table.charge_pay}):} for every test function invariant under simultaneous permutation of particle labels and positions, the remaining particle positions share a common law up to relabelling across all starting cells along \(S\), while the distinguished position is sampled uniformly in the chosen starting cell.
  \item \emph{Paired second-moment bound (\code{Table.charge_two}):} for nonnegative spatial tests, averaging over candidate label choices bounds the paired second moment by the adjusted spatial weight (\code{adjustment}) multiplied by the factor
  \[
    \mathrm{expense} = 1.026 \exp\bigl(5.72\,\mathrm{due} + \mathrm{collisionCost}\bigr),
  \]
  where \(\mathrm{due}\) accounts for the contact burden of distinguished marks and of marks on each path adjacent to the other path, and \(\mathrm{collisionCost}\) bounds shared- and nearby-mark collisions, provided every region's neighborhood is visited at most \(619\) times per path. For each admissible injective mark family (such as adjacent-pair marks of a fixed orientation), an adaptive reserve-switch weight \(R_k \in [0,1]\) keeps the spatial integral of \(\sum_k \rho r_{\mathrm{cell}}^3 R_k\) bounded by \(3.5 \times 10^{-5} N Z_*\) (\code{risk_budget}).
\end{itemize}

Probabilistically, our multiscale paths draw on the unpredictable-path construction of Benjamini, Pemantle, and Peres~\cite[Theorem~1.3]{bpp1998}, while the Lipschitz detours, cyclic role exchanges, and paired-path comparisons adapt the continuum framework of~\cite[Secs.~8--10]{oaibec} (cf.\ also the low-filling lattice treatment in~\cite{goelbh}) to finite periodic tori supporting both open and once-winding paths.

To keep exponential moments of \(\mathrm{due}\) and \(\mathrm{collisionCost}\) between two long paths bounded uniformly in the path length (and hence in \(\ell\)), we randomize both open and once-winding paths by superposing independent finite uniform transverse displacements across multiple longitudinal scales (\code{BH/ChoicesOfPaths.lean}, \code{BH/Routes.lean}):
\begin{enumerate}
  \item \emph{Geometric collision decay in the 2D transverse slice:} for scale index \(k \ge 6\), each eightfold increase in longitudinal span quadruples the transverse displacement width. Because the transverse cross-section is two-dimensional, the area grows by \(4^2 = 16\) while the longitudinal span grows by \(8\), yielding a geometric series of ratio \(8/4^2 = 1/2\) that sums to a finite constant independent of \(\ell\) (\code{total_rate}, \code{plain}, \code{anchored}).
  \item \emph{Periodic Lipschitz detours around depleted blocks:} depleted mark regions depend solely on the conserved exterior data \(\Xi\). Dividing the longitudinal axis into blocks of \(264\) to \(309\) cells, we construct a minimal periodic Lipschitz detour height changing by at most \(1\) between adjacent blocks, where every ascent is certified by a depletion witness (Figure~\ref{fig:mechanism}(c)). Extracting separated witnesses and applying the simultaneous exponential tail \(8 Z_* \ee^{-294\abs{I}}\) of Section~\ref{subsec:bridges} shows that failure of admissibility or endpoint conditions has probability at most \(10^{-32}\) (\code{works_often}), while local multiplicity stays within the budget of \(619\).
\end{enumerate}

\subsection{Projection to physical configurations}\label{subsec:projection}

Write \(W_{\mathrm{phys}}(M,Y) = \ee^{-6\beta N} \psi_s^M(Y)^2\) for the shifted exact physical two-time weight at slice \(s\), satisfying \(\sum_{M,Y} W_{\mathrm{phys}}(M,Y) = Z_*\). For a marked payment \(W(\mathbf a, i)\) supported where label \(i\) carries its current cell's single-cell mark, projecting onto physical data \((M, Y, i)\) yields \(w(M,Y,i)\) with physical quadratic cost
\begin{equation}\label{eq:Q-cost}
  Q_s(w) = \sum_{M,Y,i} \frac{w(M,Y,i)^2}{W_{\mathrm{phys}}(M,Y)}.
\end{equation}
Let \(p_{\mathrm{mark}} \in [0.0397, 0.045]\) be the free-proposal single-cell mark rate (\code{Principal.port} in \code{BH/PairedPaths.lean}) and \(d_x = \rho\abs{Q_x}\) the expected particle count of cell \(Q_x\). Splitting the empirical cell mark count \(z_x\) into three regimes bounds inverse-count factors \(p_{\mathrm{mark}} d_x^2 / \max(z_x, f_{\mathrm{res}})\) (\code{premium_bound}). On a sufficiently fine finite mesh \(n\) (guaranteed to exist at every interior slice \(s \in [2h^2, \beta - 2h^2]\) by \code{in_frame} in \code{BH/Displacements.lean}), the projected marked weight lies within \((1 \pm 10^{-8}) W_{\mathrm{phys}}\) (\code{stable_limit}), the integrated relative entropy is at most \(N Z_*/4{,}000{,}000\) (\code{charge_bound}), and the summed squared bias of conditional mark probabilities relative to \(p_{\mathrm{mark}}\) is at most \(6 \times 10^{-8} N Z_*\) (\code{test_bias}). Consequently (\code{mean_price} for unit-intensity families, and its scaled counterpart \code{scaledQuote_bound} for intensity \(\lambda \ge 0\)): whenever a nonnegative marked payment \(W\) has total mass at least \(0.9999 N Z_*\) and satisfies \(p_{\mathrm{mark}}\) times its marked second moment \(\le (1 + e_{\mathrm{ex}}) N Z_*\) for \(e_{\mathrm{ex}} \ge 0\), its projection \(w\) obeys
\begin{equation}\label{eq:mean-price}
  Q_s(w) \le (1.006 + 3.68\, e_{\mathrm{ex}})\, N Z_*
\end{equation}
(and the identical bound holds for a family \((W_e)\) when mass, pre-projection second moment, and projected cost \(Q_s(w_e)\) are all averaged uniformly over \(e\)). More generally, for an oriented flow of intensity \(\lambda \ge 0\) with total mass at least \(0.9999\lambda N Z_*\) and \(p_{\mathrm{mark}}\) times its marked second moment at most \((1.051\lambda^2 + 3.2\times 10^{-10}) N Z_*\), \code{scaledQuote_bound} gives \(Q_s(w) \le (1.194\lambda^2 + 2\times 10^{-9}) N Z_*\).

\subsection{Open paths and the condensate fraction}\label{subsec:open-condensate}

Fix the midpoint slice \(s = \beta/2\). For \((M, Y, i)\) and a target site \(z \in \Lambda_\ell\), write \(a = \ee^{-3\beta N} v_{\beta/2}^M(Y) > 0\) and \(b = \ee^{-3\beta N} v_{\beta/2}^M(Y[i \mapsto z]) > 0\), where \(Y[i \mapsto z]\) replaces coordinate \(Y_i\) by \(z\). Then \(W_{\mathrm{phys}}(M,Y) = a^2\), and averaging over \(z \in \Lambda_\ell\) uniformly yields the exact condensate identity (\code{jumpPair_total} in \code{BH/Displacements.lean})
\begin{equation}\label{eq:jump-pair-total}
  \frac{1}{V} \sum_{z \in \Lambda_\ell} \sum_{M,Y,i} a b = N Z_*\, q_0.
\end{equation}
Construct the open-path marked transport weight between the cell of \(Y_i\) and the cell of \(z\) (choosing the longest displacement coordinate as longitudinal axis, folding transverse sway back to fix both endpoints, and averaging uniformly over \(z \in \Lambda_\ell\) and over which endpoint initiates the exchange). The paired open-path bound (\code{plain_pair}) is at most \(1.049 N Z_*\), yielding a projected weight \(w_e(M,Y,i)\) (indexed by \(e = (\text{dir}, z) \in \{0,1\} \times \Lambda_\ell\)) with pre-projection excess \(e_{\mathrm{ex}} = 0.053\) (\code{fresh_cost}) and hence, via~\eqref{eq:mean-price},
\begin{equation}\label{eq:open-moments}
  \E_e \sum_{M,Y,i} w_e \ge 0.9999\, N Z_*, \qquad
  \E_e\, Q_{\beta/2}(w_e) \le 1.202\, N Z_*.
\end{equation}
Define the antisymmetric ratio \(\tau = (b - a)/(b + a)\). Because \(\tau\) is permutation-invariant and negates upon reversing the move \(Y_i \leftrightarrow z\), the role-exchange symmetry (\code{fresh_eval}) gives exact cancellation:
\begin{equation}\label{eq:tau-cancel}
  \E_e \sum_{M,Y,i} w_e\,\tau = 0.
\end{equation}
Now observe the pointwise scalar inequality (\code{jumpTest_bound} in \code{BH/Displacements.lean}): for all \(a, b > 0\) and \(w \in \R\),
\begin{equation}\label{eq:jump-scalar}
  \frac{8}{5}(w + w\tau) = 2\left(\frac{4 w}{5 a}\right)\!\left(\frac{2 a b}{a + b}\right)
  \le \frac{16}{25}\frac{w^2}{a^2} + \left(\frac{2ab}{a + b}\right)^2
  \le \frac{16}{25}\frac{w^2}{a^2} + a b,
\end{equation}
since \(4 a b \le (a + b)^2\). Summing~\eqref{eq:jump-scalar} over \((M,Y,i)\), averaging over \(e\), and substituting~\eqref{eq:jump-pair-total}--\eqref{eq:tau-cancel} yields
\[
  \frac{8}{5}(0.9999\, N Z_*) \le \frac{16}{25}(1.202\, N Z_*) + N Z_*\, q_0.
\]
Dividing by \(N Z_* > 0\) produces \(q_0 \ge 1.6 \times 0.9999 - 0.64 \times 1.202 = 0.83056 \ge 83/100\) (\code{City.condensate}). Combining with Proposition~\ref{prop:small-box} establishes \(q_0 \ge 83/100\) for all \(\ell \ge 3\) at \(\Tdim > 0\), and Lemma~\ref{lem:gram-lower} immediately gives \(\gamm_{xy} \ge (2\cdot 83/100 - 1)\rho = 33\rho/50\).

\subsection{Winding paths and superfluid stiffness}\label{subsec:winding-stiff}

Fix an axis \(j \in \{0,1,2\}\) as longitudinal and fix any interior time slice \(s \in [2h^2, \beta - 2h^2]\). Average over paths winding once around the cell torus in direction \(j\), uniformly over transverse starting cells. For each axis \(d\) and passage sign \(\pm\), define the pre-detour signed passage intensity \(\lambda_{d,\pm}\) as the uniform passage probability of the base winding path multiplied by \(m^2\). By construction (\code{BH/Routes.lean}), along the longitudinal axis \(d = j\) the forward intensity is \(\lambda_{j,+} = 1\) and the backward intensity is \(\lambda_{j,-} = 0\), while along each transverse axis \(d \ne j\) reflection symmetry gives \(\lambda_{d,+} = \lambda_{d,-} \le 1/8\) (\code{intensity_long}, \code{intensity_side}, \code{lateral_max}).

For each axis \(d\) and passage sign \(\pm\) (with \(\lambda = \lambda_{d,\pm}\)), summing over all cells and linearly interpolating between the two opposite faces of each cell with convex weights \(\theta, 1-\theta \in [0,1]\) yields total mass at least \(0.9999\lambda N Z_*\) (\code{receiptView_lb}) while keeping the pre-projection quadratic coefficient at most \(1.051\lambda^2 + 3.2\times 10^{-10}\) (\code{two_faces}). Applying \code{scaledQuote_bound} (\code{receiptView_cost} in \code{BH/Winding.lean}) projects this to \(Q_s \le (1.194\lambda^2 + 2\times 10^{-9}) N Z_*\). Subtracting opposite orientations \(u - v\) gives:
\begin{itemize}
  \item \emph{Longitudinal axis (\(d = j\)):} \(v = 0\), \(\lambda = 1\), giving quadratic coefficient at most \(1.195\) (\code{long_cost}).
  \item \emph{Each transverse axis (\(d \ne j\)):} using \(\lambda_{d,+} = \lambda_{d,-} = \lambda \le 1/8\) and the identity \((u - v)^2/W = 2(u^2 + v^2)/W - 4\lambda(u+v) + 4\lambda^2 W - (u + v - 2\lambda W)^2/W\) cancels the leading \(\lambda^2\) mass and bounds the signed quadratic coefficient by \(0.013\) per transverse axis (\code{side_cost}).
\end{itemize}

Within each cell, linearly interpolating the signed loop currents between opposite cell faces in each coordinate and multiplying by \((r_{\mathrm{cell}} + 1)^2\) divided by the local transverse cell area enforces exact flux conservation at every lattice site despite the alternation of cell widths between \(r_{\mathrm{cell}}\) and \(r_{\mathrm{cell}} + 1\). Because this area factor lies in \([1, 1.0017]\), summing all three axes gives a total quadratic coefficient at most \(1.004(1.195 + 2 \cdot 0.013) = 1.225884 \le 1.23\) (\code{flow_total}).

The interpolated flow matches across every lattice edge and has zero divergence on permutation-invariant tests. Averaging over all \(N!\) label permutations preserves both the throughput (\(\ge 0.9999 N Z_*\)) and the quadratic bound (by convexity), while producing \emph{exact} edge matching and \emph{pointwise} zero divergence on every labelled configuration \(Y \in \Lambda_\ell^N\) (\code{balanced_edge}, \code{balanced_closed}). Restoring the unshifted \(Z\) normalization by dividing by \(\ee^{-6\beta N}\) and using \(2 x^2/(uv) \le x^2/u^2 + x^2/v^2\) (\code{resistance_bound}) yields a divergence-free configuration-space current \(k\) (\code{makes_loop}) with longitudinal throughput at least \(0.997 N Z\) and resistance \(\cR_s(k) \le 1.2343 N Z\) at every slice \(s \in [2h^2, \beta - 2h^2]\). Since \(\beta \ge 2^{18} h^2 = 131072(2h^2) \ge 32768(2h^2)\), Proposition~\ref{prop:twotime}(2) yields \(\Ups_{j,\ell}/t \ge 161\rho/100\) for every \(\ell \ge 800 h\) and \(\Tdim > 0\).

\subsection{Zero-temperature and thermodynamic limits}\label{subsec:limits-proof}

\begin{proof}[Proof of Theorems~\ref{thm:uniform}, \ref{thm:limits}, and~\ref{thm:bulk-optical}]
\emph{Theorem~\ref{thm:uniform}.}
Combining Propositions~\ref{prop:small-box} and Sections~\ref{subsec:open-condensate}--\ref{subsec:winding-stiff} gives \(q_0 \ge 83/100\), \(\gamm_{xy} \ge 33\rho/50\), and \(\Ups_{j,\ell}/t \ge 161\rho/100\) for all \(\ell \ge 3\) and all \(0 < \Tdim \le 2^{-18} g\rho\). At \(\Tdim = 0\), fixed-volume cooling (Proposition~\ref{prop:responses}(4)) sends \(\beta \to \infty\) along the admissible region \(\beta \ge 2^{18} h^2\), transferring all three closed lower bounds to \(\Tdim = 0\) with no loss. This proves Theorem~\ref{thm:uniform}(2) (\code{quantitative}); weakening \(83/100 \ge 4/5\), \(33/50 \ge 3/5\), and \(161/100 \ge 8/5\) and appending \(D_{j,\ell} \in [\Ups_{j,\ell}/t, 2\rho]\) from Proposition~\ref{prop:responses}(2) proves Theorem~\ref{thm:uniform}(1) (\code{uniform_order}).

\emph{Theorem~\ref{thm:limits}.}
For part (1) (\code{density_limit}), fix \(\rho_* \in (0,2]\), \(0 < g \le 2^{-26}\), and \(0 \le \Tdim \le 2^{-18} g\rho_*\), and set \(N_\ell = \lceil \rho_* \ell^3\rceil\). Then \(0 < N_\ell\), \(\rho_* \le \rho_\ell \le \min(2, \rho_* + \ell^{-3})\) (since \(2\ell^3 \in \Nat\) implies \(\lceil \rho_*\ell^3\rceil \le 2\ell^3\)), and \(\rho_\ell \to \rho_*\) as \(\ell \to \infty\). Because \(\rho_\ell \ge \rho_*\), the temperature remains admissible (\(\Tdim \le 2^{-18} g\rho_\ell\)) in every box \(\ell \ge 3\), even at the upper endpoint \(\Tdim = 2^{-18} g\rho_*\). Applying Theorem~\ref{thm:uniform}(1) at every \(\ell \ge 3\) gives \(q_0 \in [4/5, 1]\), \(\gamm_{x_\ell y_\ell} \in [3\rho_*/5, 2]\), \(8\rho_*/5 \le S_\ell \le D_\ell \le 2\rho_\ell\), and taking \(\liminf\) and \(\limsup\) as \(\ell \to \infty\) yields part (1).

For part (2) (\code{unit_filling}, \code{unit_limit}), set \(N_\ell = \ell^3\) (so \(\rho_\ell = 1\)) and \(\Tdim = g^2/2 > 0\). Since \(0 < g \le 2^{-26}\), we have \(g^2/2 \le 2^{-27} g < 2^{-18} g\), so Theorem~\ref{thm:uniform}(1) applies for every \(\ell \ge 3\) with \(\rho = 1\), yielding the uniform finite-volume inequalities and, upon taking \(\liminf\) and \(\limsup\) as \(\ell \to \infty\), all thermodynamic bounds of part (2).

\emph{Theorem~\ref{thm:bulk-optical}.}
At exact unit filling and \(\Tdim = g^2/2 > 0\), every finite-volume optical measure \(\mu_\ell = \cM_{j_\ell,\ell}\) satisfies \(\mu_\ell(\R) \le 2\) and \(\mu_\ell(\{0\}) = D_{j_\ell,\ell} \ge 8/5\) (Proposition~\ref{prop:responses}(3) and Theorem~\ref{thm:limits}(2)). Embed \(\R\) openly into the compact extended real line \(\overline\R = [-\infty, +\infty]\) (\code{EReal}) and define Borel probability measures \(P_\ell\) on \(\overline\R\) by pushing forward \(\frac{1}{2}\mu_\ell\) and placing the residual mass \(1 - \frac{1}{2}\mu_\ell(\R) \ge 0\) at \(+\infty\) (\code{Spectra.compactify} in \code{BH/Observables.lean}). By compactness of the space of Borel probability measures on \(\overline\R\) in the weak topology, there exist a strictly increasing sequence \((\ell_k)\) and a probability measure \(P\) on \(\overline\R\) with \(P_{\ell_k} \to P\) weakly. Extending any \(f \in C_c(\R,\R)\) by \(0\) at \(\pm\infty\) produces a continuous function on \(\overline\R\) whose integral against \(2 P_\ell\) equals \(\int_\R f\dd\mu_\ell\); restricting \(2 P\) to \(\R\) therefore defines a finite Borel measure \(\nu\) on \(\R\) with \(\mu_{\ell_k} \to \nu\) vaguely. Moreover, because \(\{0\}\) is closed in \(\overline\R\), the Portmanteau upper semicontinuity inequality gives \(P(\{0\}) \ge \limsup_{k\to\infty} P_{\ell_k}(\{0\}) \ge \frac{1}{2}\cdot\frac{8}{5}\), hence \(\nu(\{0\}) = 2 P(\{0\}) \ge 8/5\).

Finally, if \(\nu\) is \emph{any} finite Borel measure on \(\R\) and \((\ell_k)\) is \emph{any} sequence along which \(\mu_{\ell_k} \to \nu\) vaguely, applying the same compactness construction to the sequence \((\mu_{\ell_k})\) extracts a further subsequence converging vaguely to a limit \(\tilde\nu\) with \(\tilde\nu(\{0\}) \ge 8/5\); since integrals against all \(f \in C_c(\R,\R)\) uniquely determine a finite Borel measure on \(\R\), we have \(\nu = \tilde\nu\) and therefore \(\nu(\{0\}) \ge 8/5\) (\code{Spectra.survives}, \code{Spectra.unit_optical}).
\end{proof}

%% file: discussion.tex
\section{Discussion and Open Problems}\label{sec:discussion}

\paragraph{Order and response at unit filling.}
At exact unit filling \(N = V\), the same canonical equilibrium state exhibits both a macroscopic zero mode and a positive twist curvature throughout \(0 < g \le 2^{-26}\) and \(0 \le \Tdim \le 2^{-18} g\) (covering both the ground state \(\Tdim = 0\) and positive temperatures). Two core estimates carry the main content of Theorem~\ref{thm:uniform}, namely \(q_0 \ge 83/100\) and \(\Ups_{j,\ell}/t \ge 161\rho/100\). The uniform pointwise bound \(\gamm_{xy} \ge 33\rho/50\) follows from the condensate bound by translation invariance and positivity (Lemma~\ref{lem:gram-lower}), while the stiffness bound transfers to the optical Drude weight \(D_{j,\ell}\) because the equal-energy current term in~\eqref{eq:drude-ups-gap} is nonnegative (vanishing identically at \(\Tdim = 0\), with no equality required at \(\Tdim > 0\)). Along all integer side lengths \(\ell \to \infty\) at fixed positive temperature \(\Tdim = g^2/2\), Theorem~\ref{thm:bulk-optical} further ensures that every vague limit of the finite-volume optical measures retains a zero-frequency Drude atom of mass at least \(8/5\).

\paragraph{Connection to optical-lattice experiments.}
Ultracold bosonic atoms in three-dimensional cubic optical lattices realize the soft-core Bose--Hubbard Hamiltonian~\eqref{eq:intro-H} as an effective description (with additional harmonic confinement in experiments)~\cite{jaksch1998,greiner2002}. Herc\'e et al.~\cite{herce2021} used time-of-flight detection to reconstruct the three-dimensional momentum distribution of trapped lattice bosons; comparing its central peak with the zero-momentum occupation \(N q_0\) on a homogeneous torus requires accounting for the trap. For the dynamical current response, Tokuno and Giamarchi~\cite{tg2011} proposed measuring energy absorption under weak periodic phase modulation of the lattice; because the frequency prefactor in that absorption rate suppresses the zero-frequency Drude peak, phase-modulation absorption alone does not directly measure the Drude atom bounded here.

\needspace{4\baselineskip}
\paragraph{Open problems.}
\begin{enumerate}
  \item \emph{Larger couplings and critical boundaries.} The conditions \(g \le 2^{-26}\) and \(\Tdim \le 2^{-18} g\rho\) are explicit sufficient bounds for the simultaneous superfluid phase. Extending rigorous canonical estimates at unit filling toward the finite-temperature phase boundary and the zero-temperature Mott transition \(U_c/t = 29.34(2)\)~\cite{cps2007} remains open.
  \item \emph{Thermodynamic limits and limit order.} Here twist derivatives, optical boundary values \(\eta \downarrow 0\), and cooling limits \(\beta \to \infty\) are taken at fixed volume before sending \(\ell \to \infty\). Takasan, Oshikawa, and Watanabe~\cite{tow2023} illustrate the subtlety of interchanging size and frequency limits in a one-dimensional system with a defect. For the three-dimensional Bose--Hubbard gas, proving uniqueness of the limiting equilibrium state or optical measure, controlling the reversed limit order (volume limit before \(\eta \downarrow 0\)), and determining the pointwise DC behavior of the regular (\(\omega \ne 0\)) conductivity remain open.
  \item \emph{Macroscopic exchange cycles.} In the path-integral representation of the Bose gas~\cite{feynman1953}, the twist curvature probes the variance of the \emph{total} winding~\cite{pc1987,rousseau2014}, whereas the lengths of individual permutation cycles carry distinct statistical information~\cite{ueltschi2006}. In spatial random permutations with unit cycle weights at supercritical density, Betz and Ueltschi~\cite[Theorem~2.1]{bu2011} established a Poisson--Dirichlet law \(\mathrm{PD}(1)\) for normalized macroscopic cycle lengths. Whether the interacting canonical Bose--Hubbard gas exhibits the same \(\mathrm{PD}(1)\) law at fixed positive temperature, density, and repulsion remains open.
\end{enumerate}

%% file: verification.tex
\section{Formal Verification in Lean 4}\label{app:verification}

All seventeen public theorems underlying Propositions~\ref{prop:model}--\ref{prop:responses} and Theorems~\ref{thm:uniform}--\ref{thm:bulk-optical} have been formalized and mechanically verified from first principles in Lean~4.36.0~\cite{lean4} with Mathlib~v4.36.0~\cite{mathlib} (Lean commit \code{611c117bfaf7b7ae}, Mathlib commit \code{fc4f59e577feb1a4}) in the accompanying standalone Apache-2.0 Lake package \code{cubic-bose-hubbard-bec-lean} (publicly available at \url{https://github.com/takkyu2/cubic-bose-hubbard-bec-lean} and archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25576090}). Every analytical constant is proved using exact rational arithmetic inside Lean; no external mathematical-physics theorem, floating-point approximation, numerical diagonalization, or Monte Carlo input enters any proof.

\subsection{Declaration concordance}\label{subsec:concordance}

The independent specification file \code{Challenge.lean} (298 physical lines, 15,315 bytes) imports only \code{Mathlib}, states all model definitions in the \code{BH} namespace (encoding \(\ell = L + 3 \ge 3\)), proves the auxiliary Hermiticity lemma \code{H_hermitian} needed to define the eigenbasis, and places one intentional \code{by sorry} slot at each of the seventeen public comparison targets listed in \code{comparator.json}. The proof entry point \code{Solution.lean} (211 lines) imports no part of \code{Challenge.lean}; it builds from a verbatim copy of the model definitions in \code{BH/Model.lean} across 21 dependency-ordered implementation modules under \code{BH/} (totaling 50,823 lines). Across the package there are 25 Lean \code{module} files totaling 51,476 physical lines (2,017,674 bytes, longest file \code{BH/PairedPaths.lean} at 4,143 lines), within a 46-file standalone repository occupying 2,209,777 bytes (2.11~MiB, excluding \code{.git} and \code{.lake}).

Table~\ref{tab:concordance} lists all seventeen comparison targets in \code{Challenge.lean} and \code{Solution.lean} alongside the corresponding statements in this paper.

\begin{table}[htbp]
\centering\footnotesize
\caption{Concordance between the seventeen targets in \code{Challenge.lean} and \code{Solution.lean} (namespace \code{BH}) and the manuscript statements.}
\label{tab:concordance}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{3.0cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Manuscript statement & Lean target (\code{BH.*}) & Primary implementation modules\\
\midrule
Proposition~\ref{prop:model}(1) & \code{nonvacuity} & \code{Model}, \code{Equilibrium}, \code{Observables}\\
Proposition~\ref{prop:model}(2) & \code{cubic_model} & \code{Model}, \code{Equilibrium}, \code{Sectors}\\
Proposition~\ref{prop:model}(3) & \code{canonical}, \code{ground_state} & \code{Model}, \code{Equilibrium}, \code{Observables}\\
Proposition~\ref{prop:model}(4) & \code{one_body} & \code{Model}, \code{Equilibrium}, \code{Observables}\\
Proposition~\ref{prop:responses}(1) & \code{peierls} & \code{Model}, \code{Equilibrium}, \code{Observables}\\
Proposition~\ref{prop:responses}(2) & \code{responses} & \code{Model}, \code{Equilibrium}, \code{TwoTime}, \code{Observables}\\
Proposition~\ref{prop:responses}(3) & \code{optics}, \code{linear_response} & \code{Model}, \code{Equilibrium}, \code{Observables}\\
Proposition~\ref{prop:responses}(4) & \code{cooling} & \code{Equilibrium}, \code{TwoTime}\\
Proposition~\ref{prop:responses}(5) & \code{ideal} & \code{Model}, \code{Equilibrium}, \code{Observables}\\
Theorem~\ref{thm:uniform}(1) & \code{uniform_order} & \code{TwoTime}, \code{KineticControl}, \code{Sectors}--\code{Winding}\\
Theorem~\ref{thm:uniform}(2) & \code{quantitative} & \code{TwoTime}, \code{KineticControl}, \code{Sectors}--\code{Winding}\\
Theorem~\ref{thm:limits}(1) & \code{density_limit} & \code{Winding}, \code{Observables}\\
Theorem~\ref{thm:limits}(2) & \code{unit_filling}, \code{unit_limit} & \code{Winding}\\
Theorem~\ref{thm:bulk-optical} & \code{bulk_optical} & \code{Winding}, \code{Observables}\\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Local verification record}\label{subsec:verif-record}

As documented in \code{docs/Verification.md} of the accompanying package, local mechanical verification was executed on 2026-12-23 UTC on arm64 macOS~27.2.1 (10 logical CPUs, 24~GiB RAM, single-threaded Lean workers, \code{VERIFY_JOBS=2}) in two sequential stages:
\begin{enumerate}
  \item \emph{Single-pass clean build, interface check, and axiom audit (\code{scripts/verify.sh}):} validated package metadata, verbatim official Apache-2.0 \code{LICENSE} text, pinned dependency checkouts, \code{module} headers, file-size and line-count limits, prohibited tokens, and import-graph acyclicity (\code{scripts/check.py}); compiled \code{Challenge} (42.10~s, emitting only the 17 expected \code{sorry} warnings) and \code{Solution} plus all 21 \code{BH/} modules (1,047.12~s, zero warnings) once from an empty build directory (1,533.82~s total wall time, exit~0, peak single-process RSS 2,908,815,360 bytes); checked \code{Axioms.lean} in parallel with an independently restated namespace \code{Restated}; and audited all 8,068 local kernel declarations in \code{Solution} (6,382 theorems, 1,513 definitions, 57 inductive types, 59 constructors, and 57 recursors, with zero opaque or axiom declarations) and all 49 non-placeholder declarations in \code{Challenge} via \code{scripts/Interface.lean} (331.06~s), checking body-for-body equality of all 42 named model declarations. All 17 public targets and all 17 restated targets depend solely on Lean's three standard axioms \code{[propext, Classical.choice, Quot.sound]}.
  \item \emph{Dual-kernel Lake Comparator replay (\code{scripts/compare.sh}):} verified that the committed \code{comparator.json} omits \code{external_kernels}, generated a temporary configuration enabling \code{con-ron --jobs=2 --verified}, and ran \code{lake comparator} inside a network-disabled macOS Seatbelt sandbox (945.43~s total wall time, exit~0, peak single-process RSS 4,758,650,880 bytes). Both \code{con-ron} (accepting all 65,031 exported declarations in approximately 95.29~s) and Lean's default kernel (approximately 343.16~s) independently accepted all seventeen comparison targets.
\end{enumerate}
For the published standalone repository, the SHA-256 digests of the 25 Lean source files (\code{lean-sha256}) and of all 36 verification inputs (\code{inputs-sha256}: 25 Lean files plus 11 support, metadata, and verification-script files) are, respectively,
\[
\begin{gathered}
  \text{\small\code{4b9a10293f457c889a7c55b580159483c9a107186a65333a44976e6acfc4a597}},\\
  \text{\small\code{db5af7df10c11be027a59e080d98a68335dcb2ea728f4f36ffb7f05a6a1f4a7d}}.
\end{gathered}
\]
The timed build and comparator logs above were recorded prior to final metadata and documentation alignment; all 25 Lean source files (\code{lean-sha256}), \code{scripts/verify.sh}, \code{scripts/compare.sh}, \code{comparator.json}, \code{LICENSE}, and the pinned Lake/toolchain manifests remain byte-for-byte unchanged, and the static source, metadata, and manifest audits pass on the published tree.

\par\smallskip\noindent\emph{Scope of verification.}\enspace
The verification above reports local self-assessment on macOS (together with local static metadata and source checks against \code{PalomarRegistry/PalomarSubmission}) rather than hosted Linux registry execution or independent peer review. The English exposition in Sections~\ref{sec:intro}--\ref{sec:discussion} summarizes and explains the formalized mathematics and carries no separate machine certification independent of the Lean proof terms.